\documentclass[11pt,letterpaper]{article}
\ifdefined\pdfobjcompresslevel\pdfobjcompresslevel=0\relax\fi
\usepackage[margin=1in,includefoot]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage{microtype,booktabs,array,enumitem,needspace}
\usepackage[bookmarksnumbered,hidelinks,pdfauthor={Or Lasri},
pdftitle={Perfect Secret Sharing for Almost All Access Structures: One-Bit and Amortized Constructions}]{hyperref}
\usepackage{bookmark}
\bookmarksetup{depth=2}
\allowdisplaybreaks[1]
\setlist{topsep=4pt,itemsep=3pt,parsep=0pt,leftmargin=*}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\numberwithin{equation}{section}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\G}{\Gamma}
\newcommand{\K}{\mathbb K}
\newcommand{\F}{\mathbb F}
\newcommand{\V}{\mathcal V}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\1}{\mathbf 1}
\newcommand{\id}{\mathrm{Id}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\INDEX}{\mathsf{INDEX}}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\questionhead}[1]{\par\smallskip\noindent\textbf{#1?}\enspace}
\newcommand{\rate}{3.2839379821}
\newcommand{\Lstar}{L_*}
\newcommand{\pair}[1]{\langle #1\rangle}
\newcommand{\sm}{\setminus}
\newcommand{\bit}{\mathbb F_2}
\newcommand{\Tcal}{\mathcal T}
\newcommand{\ruletitle}[1]{\par\Needspace{8\baselineskip}\medskip\hrule height .65pt\smallskip\noindent\textbf{#1}\par\smallskip\hrule height .3pt\smallskip}
\newcommand{\ruleend}{\par\smallskip\hrule height .65pt\medskip}
\title{\fontsize{16}{20}\selectfont\bfseries Perfect Secret Sharing for Almost All Access Structures:\\
One-Bit and Amortized Constructions}
\author{Or Lasri\\[3pt]
\small Faculty of Computer and Information Science\\
\small Ben-Gurion University of the Negev, Beer Sheva, Israel\\
\small\texttt{orshlomo@post.bgu.ac.il}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove that a $1-o(1)$ fraction of the labeled monotone access
structures on $n$ parties admit perfect secret-sharing schemes with
the following properties. For a one-bit secret the maximum share size
is $O(n^{\rate})$ bits and the total share size is
$O(n^{4.2839379821})$ bits. For all secret lengths above a threshold
of $2^{O(n\log n)}$ bits, binary multilinear schemes achieve constant
information ratio. For every fixed $C>1$ we can lower the threshold
to at most $2^{Cn}$ bits with ratio $O_C((n/\log n)^{1/(C-1)})$.
This separates the typical case from the worst case, where a
superpolynomial information ratio is necessary even for arbitrarily long secrets.

The one-bit result follows from a general reduction. If perfect
conditional disclosure of secrets for $\INDEX$ with one sender per
address bit costs $C(n)$ bits in total on addresses of length at most
$n$, the maximum share size is $O((C(n)+n\log n)\log n)$ bits.
To instantiate this reduction we adapt and analyze existing
polynomial-communication techniques for distributed disclosure.

For long secrets, we encode a coalition's address by a product of
commuting linear maps. Using polynomial remainders, a coalition
evaluates the whole product at the cost of one vector per party.
We then pack many secret symbols into one interpolation. Both reductions exploit a local sparsity
property on the two layers adjacent to the middle. A lower bound
of Beimel and Farr\`as implies that constant ratio requires
exponentially long secrets in the multilinear model.
\end{abstract}

\pdfbookmark[1]{AI Disclosure}{aidisc}
\section*{AI Disclosure}
The author formulated the research questions, set the targets and
directed the investigations. OpenAI's ChatGPT and Codex systems
generated substantial parts of the mathematics, including constructions,
proofs and parameter choices, and drafted this manuscript. The author
and Amos Beimel reviewed the general local-decoding framework and
elementary packed Reed--Muller protocols in their separate work on
conditional disclosure. The reductions to secret sharing and the
distributed protocol presented here underwent AI-assisted mathematical
review and computational checks. The manuscript has not undergone
complete independent human review or formal verification.
\clearpage

\section{Introduction}\label{sec:intro}

A dealer wants to distribute a secret among $n$ parties. The dealer
specifies which sets of parties can reconstruct the secret. Every
other set, even when its members pool their shares, should learn
nothing about the secret. Which choices of the authorized sets
make this task expensive?

For threshold access structures, Shamir's scheme~\cite{Shamir} allows
each party to hold just one field element per secret field element.
There are also monotone access structures for which the largest share
must have entropy at least
$n^{(1/2-o(1))\log\log n}$ times that of the secret, by the recent
result of B{\l}asiok et al.~\cite[Theorem~1]{Worst}. In particular,
the worst-case complexity is superpolynomial even if the secret can be
arbitrarily long. The number of monotone access structures on a labeled
set of $n$ parties is doubly exponential. One might expect a random
choice from such a large family to give further examples of hard
access structures.

Beimel and Farr\`as~\cite{BF} initiated a systematic study of the
share size of almost all access structures. They showed that the
largest share for a one-bit secret can be subexponential for almost all
structures. Their result exploits the fact that only a few consecutive
sizes of sets need to be considered. It uses the construction of
Liu and Vaikuntanathan~\cite[Section~3, in particular Corollary~3.7]{LV} for such functions, which combines
balanced partitions with conditional disclosure of secrets (CDS).

There is a second way to measure
the cost. We can let the dealer share a long string and ask how much
each party pays per secret bit. Repetition of a one-bit scheme gives
the same cost per bit at every length. To do better one must arrange
for a single share to serve many secret coordinates.

\subsection{Our results}

Write $M$ for the maximum length of a share, $M_{\rm tot}$ for the sum
of the lengths and $L$ for the secret length, all in bits. We measure
the information ratio by $\rho=M/L$. The probability space consists of
all monotone access structures on the fixed party set $[n]$, with equal
weight for each structure.

\begin{theorem}[Main results]\label{thm:main}
There are families of relative size $1-o(1)$ on which all of the
following statements hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $L=1$ there is a perfect scheme with
$M=O(n^{\rate})$ and $M_{\rm tot}=O(n^{4.2839379821})$.
In particular, $M=O(n^{3.284003})$ and $M_{\rm tot}=O(n^{4.284003})$.
\item For every integer $L\ge L_0(n)$, where $L_0(n)=2^{O(n\log n)}$,
there is a perfect binary multilinear scheme with $\rho=O(1)$.
\item For every fixed $C>1$ and all sufficiently large $n$, one can
instead take $L_0(n)\le 2^{Cn}$ with
$\rho=O_C((n/\log n)^{1/(C-1)})$ in the same multilinear model.
\end{enumerate}
\end{theorem}

The probability in the theorem concerns the access structure alone.
Once a structure is fixed, correctness and privacy hold exactly.
The bounds are asymptotic. We allow unbounded local computation and
public descriptions of arbitrary finite size. In particular, the
one-bit proof uses very large constants.

For the first result, let $C(n)$ bound the total communication of perfect
distributed $\INDEX$ with at most $n$ address bits, one sender per bit,
a single database holder and a one-bit secret. We prove
\begin{equation}\label{eq:intro}
 M=O\big((C(n)+n\log(n+1))\log(n+1)\big).
\end{equation}
Theorem~\ref{thm:reduce} proves~\eqref{eq:intro} using the CDS protocol
as a black box. In fact it suffices to have the same bound separately for each fixed table. A holder of the entire address might send a function
of all its bits. Our reduction needs a message for each bit that can
be computed without the others. Appendix~\ref{sec:cds} supplies the
quantitative bound for this setting by adapting the techniques
discussed below. Improvements in $C(n)$ would carry over directly.

For the other two results we share many bits at once. A coalition
can evaluate a lookup by combining one polynomial remainder per
member. The cost of this operation depends on the size of the
vectors being shared. The number of symbols packed into these vectors
determines the tradeoff between information ratio and secret length.

\begin{table}[tb]
\renewcommand{\arraystretch}{1.13}
\centering\small
\caption{One-bit secrets for almost all access structures. The cost is the maximum share size in bits.}\label{tab:short}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
Source & Maximum share size\\\midrule
Beimel and Farr\`as~\cite[Theorem~3.3(1)]{BF} & $2^{O(\sqrt n\,\log n)}$\\
Ball, Podolskii and Prior~\cite{BPP} via Note 120~\cite[Section~3]{Note120} & $n^{O(\log n)}$\\
Theorem~\ref{thm:main}(i) & $O(n^{\rate})$\\
\bottomrule
\end{tabular*}
\end{table}

\begin{table}[tb]
\renewcommand{\arraystretch}{1.13}
\centering\small
\caption{Perfect multilinear schemes for almost all access structures.
Lengths are sufficient block lengths or upper bounds on them. For Note 120
they count symbols over any finite field, hence bits over $\bit$. We
use the three-layer bounds from Theorem~8.2 and the remark following it.}
\label{tab:long}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Source & Length scale & Maximum ratio\\\midrule
Beimel and Farr\`as~\cite[Theorem~3.3(3)]{BF} & sufficiently long$^{\dagger}$ & $2^{O(\sqrt{n\log n})}$\\
Beimel and Nir~\cite[Corollary~1.4]{BN} & sufficiently long & $O(n^5)$\\
Note 120~\cite{Note120}, part (a) & $(4n)^n$ & $O(n^4)$\\
Note 120, part (b), $0<\eta\le1$ & $2^{(1+\eta)n}$ & $O_\eta(n^{4+2/\eta})$\\
Note 120, part (c) & $2^{2^n-1}$ & $O(n^3)$\\
Theorem~\ref{thm:main}(ii), binary & $2^{O(n\log n)}$ & $O(1)$\\
Theorem~\ref{thm:main}(iii), binary & $2^{Cn}$ & $O_C((n/\log n)^{1/(C-1)})$\\
\bottomrule
\end{tabular*}
\par\smallskip
\begin{minipage}{\linewidth}\footnotesize
$^{\dagger}$Theorem~3.3(3) of~\cite{BF} states this ratio at length
$2^{n^2}$. For the cited CDS construction the block depends on both
the local alphabet and the number of senders. We use only the
sufficiently-long-secret comparison, as explained below.
\end{minipage}
\end{table}

\questionhead{How long must a multilinear secret be}
Restricting to a single field coordinate as
in~\cite{Zys26M,Note120} and using the quantitative
estimate in the proof of Beimel and Farr\`as~\cite[Theorem~3.11]{BF},
we obtain $L=\Omega(2^{n/2}/(\rho n^{5/4}))$ simultaneously over all
finite fields, for almost all access structures. Thus the one-bit
construction must use nonlinearity. For long secrets the constant
order of the ratio is best possible, whereas the minimum sufficient
length at constant ratio remains open.

\subsection{Prior and concurrent work}

Tables~\ref{tab:short} and~\ref{tab:long} separate the two length regimes.
For comparison, on \emph{arbitrary} access structures Zyskind
\cite[Theorem~1.1]{Zys26B} gives total length at most
$2^{(\log(9/7)+\eps)n}$ for one bit for each fixed $\eps>0$ and
sufficiently large $n$. In the multilinear model, Khazaei~\cite[Theorem~1.2]{Kha26}
gives a family requiring even average ratio at least $2^{\alpha n}/n$
for some $\alpha>0$, over every finite field at every secret dimension.

\lead{The two length regimes in prior work}
In~\cite[pp.~16--17]{BF} the two exponents differ. The one-bit
construction pays for short-secret CDS. In the amortized construction
the cost outside CDS is $2^{O(n/k+k\log n)}$, with
$k\asymp\sqrt{n/\log n}$, giving $2^{O(\sqrt{n\log n})}$.
The local alphabet there has size $N=\binom{n/k}{a/k}$ with
$a=\floor{n/2}-1$, suppressing rounding. Near-central weights on
balanced blocks give $\log N=n/k-O(\log n)$, so $N^k=2^{n-o(n)}$.
Applebaum and Arkis~\cite[Theorem~3.8 and Corollary~3.10]{AA}
obtain ratio four for arbitrary predicates on $[N]^k$ on a block
of $2^{N^k-1}$ field symbols. Substitution gives a much longer block
than $2^{n^2}$, and would require a further shortening argument to
justify that length. The separate binary bound
$O(\log n(\log\log n)^2)$ at $2^{n^2}$ bits
in~\cite[Theorem~5.1(4)]{BF} concerns almost all \emph{graphs}.

\lead{Slices and multislices}
A multislice of width $w$ can have arbitrary monotone behavior at $w+1$ consecutive sizes $k,\ldots,k+w$. For sufficiently long secrets, Beimel and Nir
\cite[Theorem~4.3, (4), and Corollary~4.4]{BN} obtained a parameterized bound implying
$O_w(n^{2w+1})$ over a suitable field. More precisely, when
$1\le k\le k+w<n$, their bound, with $\lambda(d,m)=\min\{d^2,m\}$ and
$z=n-k-w$, is
\[
 C_0^{w+1}\lambda(k,n-w)
 \prod_{i=0}^{w-1}\big((n-1-i)\lambda(z,n-i)\big)
\]
for an absolute $C_0$. Thus their estimate can be smaller near an
extreme layer. For $w=2$ it gives $O(n^4)$ for bounded $k$
and $O(n^3)$ for bounded $n-k$. Their typical corollary does not
specify a common numerical threshold. Almost all structures have width at most two. Our bound for \emph{every} fixed-width multislice
is $O_w(n^w)$. For example, three arbitrary consecutive layers give
$O(n^2)$. The additional saving to constant ratio uses more information
about the outer two layers.

For a single layer of fixed height $k$, constant order on long secrets
was known~\cite[Theorem~4.5]{AA}. In particular,
\cite[Corollary~4.8]{ABFNP19} gives $O(k^2)$. Our constant is
independent of the height. We return to the earlier one-bit
multislice constructions in Section~\ref{sec:bit}.

\lead{Comparison with Note 120}
Anthropic's concurrent Note 120~\cite[Theorem~6.1 and Lemma~6.2]{Note120} uses threshold
sharing and recursive instances, each omitting a party. For $n\ge2$
and an integer upper bound $c$ on the per-server CDS ratio for the $n$-bit
membership vector, its multislice bound is $1+2n^w(nc+1)$ for the
specified common blocks over $\K$ with $|\K|^\ell>n$ for
$\ell$ secret symbols. Its Theorem~8.2 gives $O(n^5)$ and $O(n^4)$ in
parts (a) and (c) under a four-layer description for odd $n$. The
three-layer description yields the entries in Table~\ref{tab:long}
for both parities, by the remark after that theorem. The note's
Theorem~7.1 uses a permutation
branching program. In its CDS theorem one server may have an
arbitrary finite input set, and $m\ge2$ bits are split among the
others. For sufficiently large $m$ the per-server ratios in parts
(a) and (b) are at most
$2m$ and $4m(2m)^{2/\eta}$ at lengths at most $(4m)^m$ and
$2^{(1+\eta)m}$, respectively. The separate truth-table protocol
used in part (c) has ratio at most four
\cite[Section~4.2 and Corollary~7.4]{Note120}. In the application
$m=n-1$, with the remaining bit held by the first sender. Thus for
width two, part (b) gives $O_\eta(n^{4+2/\eta})$ by substitution.
Section~\ref{sec:trade} also compares a different choice of the note's
parameters. The interpolation takes place over an auxiliary
field of characteristic two, whereas the random values on paths may
be taken over any finite field. Our use of commuting involutions in
the share polynomials relies on characteristic two. Combining the note's recursion with
a constant-ratio slice already gives the coarse $O_w(n^w)$ bound.
The typical result uses both a two-size construction and a way to
combine many partitions at constant cost.

\lead{Private simultaneous messages and distributed disclosure}
As observed in~\cite[Section~3]{Note120}, the private simultaneous messages result
of Ball, Podolskii and Prior~\cite[Theorem~1 and Corollary~31]{BPP} gives quasipolynomial one-bit
shares. To see the connection, on a fixed table use a private
simultaneous messages protocol for the bit $s f(y)$, assigning
$s$ to a separate sender. On a rejecting input the output is fixed,
so privacy of that protocol hides $s$. This suffices for the fixed
tables in the reduction and uses $m+1$ one-bit inputs for $m$ address
bits. Compare~\cite[Corollary~32]{BPP} for two inputs. Charging a
variable database as another input to that general result would
include its $2^m$ bits.

Liu, Vaikuntanathan and Wee developed the two-party PIR connection
\cite[Section~2.3, Theorem~4.2 and Remark~4.3]{LVW17} and the split
address construction~\cite[Figure~1 and Theorems~3.1, 5.1 and~6.1]{LVW18}.
For a table of $N=2^m$ bits the latter gives
$2^{O(\sqrt{\log N}\,\log\log N)}$ communication, including the
case of one holder per bit. One can always concatenate the messages
of the bits in each block. Ragavan~\cite[Theorem~10.15 and
Corollary~10.19(a)]{Rag26} gives $O(k^3)2^{O((\log m)^2)}$
communication for a variable table and \emph{every} partition among
$k$ address holders. Section~\ref{sec:lower} discusses the companion lower bound
for low-degree dealers in Note 119~\cite[Theorem~4.4]{Note119}.

\lead{Polynomial communication for CDS}
Bogner and Verduyn Lunel~\cite[Theorems~1 and~2, Corollary~3]{BV}
obtained perfect classical CDS with polynomial communication and
shared randomness for every predicate on two $n$-bit inputs.
Their conversion from small error to perfect disclosure uses
Grinko's exact privacy repair for quantum messages~\cite[Lemma~7]{Grinko}
in classical form. The Prove2Me results of Bogner~\cite{Bogner},
{\O}stergaard~\cite{OstTight,OstSchedule} and Lasri~\cite{Lasri17}
give successively smaller exponents for two senders. In particular,
the last result gives $O(n^{3.2840025481+\eps})$ bits for every
fixed $\eps>0$ in that model.

The framework for distributed CDS with polynomial communication
was already circulating in the research community. We acknowledge
in particular the distributed correction method attributed to
Philip Verduyn Lunel in that circulation. We make no priority claim for the distributed framework. To instantiate Theorem~\ref{thm:reduce} we
need a bound in terms of the address length $n$ when the database
has $2^n$ entries and the address may be split among $n$ senders.
Appendix~\ref{sec:cds} gives this analysis.

\subsection{Overview of the constructions}

\lead{Why it matters which sets occur on the outer layers}
Suppose a structure has only one undecided layer, at size $a$. Following~\cite[Theorem~7.10]{BKN18}, give
each party the message for a present address bit. Distribute the
message for its absence by an $a$-out-of-$(n-1)$ threshold among the
other parties. An $a$-set sees precisely one version per address bit.
With a second undecided layer, an unauthorized $(a+1)$-set might
see both versions of many messages. Privacy of one CDS transcript
says nothing about this larger view.
Robust CDS
\cite[Definitions~4.1--4.2 and~4.11, Section~5]{ABNP20}
protects designated collections of messages for several local inputs.
We instead control which messages can be opened.

We separate the problem by the sizes of the authorized and unauthorized
sets. The difficult comparison is an authorized $a$-set against an
unauthorized $(a+t)$-set. We discard a few cells of a partition of
the parties. Counts on these cells distinguish the sizes, while the
remaining coordinates still distinguish the two families of sets.
The counts allow us to control access to the messages for absent
parties. Almost all structures have so few nearby exceptional sets
that a short list of partitions suffices simultaneously for every
coalition. The argument uses a weighted deletion estimate for the defects
in the description of Korshunov and Shmulevich~\cite{KS00} and a
counting correspondence between
antichains and prescribed outer-layer values. An upper minimal
authorized set and an upper unauthorized set play different roles
in this correspondence.

\lead{The role of distributed lookup}
For each retained projection the dealer prepares both versions of
each address message on one common tape. The counts ensure that a
loser can obtain at most the messages in a single rejecting
transcript. This is where joint CDS privacy suffices. Each partition
costs $O(C(n)+n\log(n+1))$ bits per party, including the shares
protecting the absence messages. The short list of partitions
accounts for the remaining logarithm in~\eqref{eq:intro}.

\lead{Why long secrets help}
Let $T_1,\ldots,T_n$ be commuting involutions on a vector space.
A party receives a remainder of a vector polynomial. At the critical
size a set $H$ can obtain exactly
\[
 S+\lambda_H\Big(\prod_{i\in H}T_i\Big)R
\]
for two chosen vectors $S,R$ and a public scalar $\lambda_H$.
For translations the product implements the whole address. The cost
of a share is one vector, independently of the number of factors in
the product. We choose the two endpoints of several such polynomials
so that their revealed vectors implement a packed interpolation.
This adapts a technique of Beimel and Lasri~\cite[Sections~3--4 and~8]{BL}.
An arbitrary multilinear CDS transcript need not have the endpoint
form. We give the complete construction here.

\lead{From logarithmically many partitions to constant cost}
With a one-bit secret we can afford to repeat for every partition.
For long secrets we encode the secret across the partitions by polynomial
evaluation. When different winners succeed in different trials we use
erasure correction~\cite{DJM98}. When different losers are protected in different
trials we use random low coefficients. This distinction lets us handle
sparsity on either side.

\section{Preliminaries}\label{sec:pre}
Write $[n]=\{1,\ldots,n\}$, identify sets with their characteristic
vectors, and put $\mathcal L_a=\binom{[n]}a$. We use binary logarithms
except in $\ln$ and $\exp$. Write $h_2$ for binary entropy.
A labeled access structure $\G$ is an upward-closed subfamily of
$2^{[n]}$ with $\varnothing\notin\G$ and $[n]\in\G$.
Its members are \emph{authorized} or \emph{winning}. Other sets are
\emph{unauthorized} or \emph{losing}. A uniformly chosen $\G$ is
equivalently a uniformly chosen monotone Boolean function with the two
constant functions excluded. The bijection with antichains uses the
minimal winning sets. We never quotient by relabeling.

\begin{definition}[Perfect sharing]
A randomized dealer on input $s$ from a finite alphabet $\mathcal S$,
$|\mathcal S|\ge2$, outputs shares $(X_i)_{i\in[n]}$ in fixed alphabets.
Every $A\in\G$ has a deterministic reconstruction map taking $X_A$ to
$s$ for every secret and every tape in the support. For each $B\notin\G$
the law of $X_B$ is the same for every $s$. The lengths $L$ and $b_i$
are the logarithms of the sizes of the secret and share alphabets.
We put $M=\max_i b_i$, $M_{\rm tot}=\sum_i b_i$ and $\rho=M/L$.
Thus $\rho\le M_{\rm tot}/L\le n\rho$. For a uniform secret,
$H(X_i)/H(s)\le b_i/L$, so entropy lower bounds apply as well.
\end{definition}

A scheme is \emph{multilinear} over a finite field $\K$ if the secret,
independent uniform coins and shares are vectors over $\K$ and all
share maps are linear in the secret and coins together. Reconstruction
can then be taken linear. Indeed correctness forces the kernel of
the authorized view map into the kernel of secret projection, by
comparison with the zero input. The projection thus factors through
the image of the view and extends linearly to the ambient space. A uniform element of an affine space given by
consistent linear equations with right hand side linear in the data
can be sampled linearly by adding a uniform kernel vector to a fixed
linear solution. We use this fact throughout. For $\K=\F_{2^e}$, fixing
a binary basis gives binary multilinearity with exactly $e$ bits per
field symbol. The ratios are unchanged.

\begin{definition}[Slices and partial problems]
A $(k:k+w,n)$-multislice loses below size $k$ and wins above size
$k+w$, where $1\le k\le k+w\le n$. The width is $w$. For $w=0$ it
is a single slice. A partial problem $(\A,\B)$ requires reconstruction
only on $\A$ and privacy only on $\B$. Either family may be empty, but each $A\in\A$ must be nonempty. We always have $A\nsubseteq B$
for every $A\in\A$, $B\in\B$. For a fixed-size pair with
$\A\subseteq\mathcal L_a$, $\B\subseteq\mathcal L_{a+t}$ we call $t$
the gap.
\end{definition}

If $\A=\varnothing$, send nothing. Otherwise, if $\B=\varnothing$,
give every party the secret, at cost $L$ each. These conventions
apply before all reductions, also to restrictions of a problem.
When both families are nonempty and the minimum winning size
exceeds the maximum losing size, threshold sharing suffices.

In Shamir sharing~\cite{Shamir} over a field with more than $n$
elements, evaluate a polynomial of degree below the threshold with
constant coefficient the secret and uniform remaining coefficients.
Distinct nonzero evaluation points allow interpolation. For $h$
points below threshold, the columns of degrees $1,\ldots,h$ are a
Vandermonde matrix multiplied on the left by an invertible diagonal,
so the whole view is uniform. With $e=\ceil{\log(n+1)}$, pack a
$c$-bit payload into $\ceil{c/e}$ symbols of $\F_{2^e}$, padding
by zeros and using independent polynomials. This costs
$e\ceil{c/e}\le c+e$ bits per party. Empty payloads cost nothing.
A threshold exceeding the number of recipients is always closed
and distributes nothing.

\begin{definition}[Distributed $\INDEX$-CDS]\label{def:cds}
A database sender, Alice, holds $D\in\bit^{2^m}$. The remaining
senders hold disjoint nonempty blocks of an address $y\in\bit^m$.
The senders know a bit $s$ and share hidden randomness. Each sends
one message depending only on its local input, $s$ and the common tape.
A referee knows $D,y$. If $D_y=1$ it must recover $s$ on every tape.
If $D_y=0$ the complete transcript laws must coincide for $s=0,1$.
We use fixed message slots and count the sum of their lengths.
Variable messages of worst-case length $c>0$ may be encoded in
$c+1$ bits by enumerating the strings of length at most $c$.
\end{definition}

This is conditional disclosure of secrets~\cite[Section~3.2]{GIKM}
for a table lookup, with the split input of~\cite[Figure~1]{LVW18}
and~\cite[Definition~3.11]{Rag26}. Only the sum of the slot lengths
is charged to communication. If a holder may use only its local
input and the tape, run disclosure on a uniform shared bit $r$ and let
Alice append $s+r$. On rejection the transcript is independent of
$r$, hence the extra bit is an independent uniform bit. On acceptance
the referee recovers $r$. Our application takes one address bit per sender. Alice's
message is denoted by $T$ and the two possible messages of holder $i$
by $P_i(0),P_i(1)$. Only one of these appears in a CDS execution.
All public choices, including the table in a sharing application,
may depend on the access structure.

\subsection{Combining partial schemes}\label{sec:combine}
We use the following linear outer scheme for incomplete access
structures, in the spirit of the decomposition of van Dijk, Jackson
and Martin~\cite[Theorem~3]{DJM98}.

\begin{lemma}[Composition]\label{lem:compose}
Suppose $\A\ne\varnothing$ and $\B\ne\varnothing$.
Let $l_j:\A\to\K$ and $r_j:\B\to\K$ satisfy
\begin{equation}\label{eq:unit}
 \sum_j l_j(A) r_j(B)=1\qquad(A\in\A,\ B\in\B).
\end{equation}
Discard terms with either support empty. Suppose scheme $j$ solves
the partial problem on the supports of $l_j,r_j$ for each remaining
term, with a common vector alphabet over $\K$. Then each party pays
at most the sum of its costs in these schemes. The construction
preserves multilinearity over $\K$ and works also with arbitrary
perfect one-bit components over $\bit$.
\end{lemma}
\begin{proof}
Every discarded product vanishes identically in~\eqref{eq:unit}.
On the remaining indices choose a uniform vector of payloads in
\[
 \mathcal Z_s=\{z:\ \textstyle\sum_j l_j(A)z_j=s\ \text{for all }A\in\A\}.
\]
For fixed $B_0\in\B$, the vector $(r_j(B_0)s)_j$ belongs to
$\mathcal Z_s$. Add a uniform vector of $\mathcal Z_0$ to it and
share the resulting $z_j$ with independent component coins.
A winner recovers all summands it needs for its equation.

Fix $B\in\B$. For every increment $\Delta$, translation by
$(r_j(B)\Delta)_j$ is a bijection from $\mathcal Z_s$ onto
$\mathcal Z_{s+\Delta}$. Conditional on $z$, the joint view has
law $\bigotimes_j\mu_{j,B}(z_j)$, where $\mu_{j,B}$ denotes the
component view law. If $r_j(B)=0$ the argument is unchanged.
Otherwise $B$ is protected in component $j$ and its law is constant.
The products therefore agree pointwise under the bijection. Averaging
over the fibers gives equality of the entire view laws, without any
independence assumption on the payloads. Only component shares are
sent, and the outer sampling is linear.
\end{proof}

The two elementary composition rules also underlie the recursive
formula construction of Benaloh and Leichter~\cite[Section~3, Theorem~2]{BL88}.

In particular, partition either family into nonempty classes. For
a winner partition take class indicators on the left and ones on
the right, giving independent sharings of the same secret. For a
loser partition reverse the roles, giving a uniform additive split.
Partitioning both sides uses the products of the two sets of
indicators. We omit empty classes and zero products throughout,
including after projection and assignment to trials.

\begin{lemma}[Reducing a positive gap to equal sizes]\label{lem:van}
For a nonempty pair of gap $t>0$ with common vector alphabet over $\K$, let $b_0$ bound each party's cost for equal-size partial
problems on at most $n$ parties with the chosen secret alphabet.
A sufficient cost for each party is
\[
 b_0\binom nt+L\sum_{j=1}^t\binom{n-1}{j-1}.
\]
\end{lemma}
\begin{proof}
Write $u=|A\sm B|$, so $|B\sm A|=u+t$. Vandermonde's identity gives
\[
 1=\binom{u+t}t-\sum_{j=1}^t\binom tj\binom uj .
\]
Expand the first term into products of indicators for $A\cap J=\varnothing$
and $J\subseteq B$, over $t$-sets $J$. Off $J$ both sets have size
$a$ and their lists are disjoint, since equality would imply
$A\subseteq B$. Use equal-size sharing there, giving no shares to $J$. For the negative terms
expand over $j$-sets $J\subseteq A\sm B$ and attach the scalar to the
loser indicator. Give that payload to one fixed member of $J$.
Apply Lemma~\ref{lem:compose}, reducing the identity in the chosen
field, omitting empty supports or zero coefficients.
Only the $\binom{n-1}{j-1}$ sets of size $j$ containing a party can charge it $L$ bits each.
\end{proof}

\section{The structure of almost all access structures}\label{sec:structure}
Write $m\in\{\floor{n/2},\ceil{n/2}\}$ and $N=\binom nm$. Two
distinct sets on the same level are adjacent if their Hamming distance
is two. We specify precisely which part of the enumeration theory
we use.

\begin{theorem}[Korshunov {\cite{Kor81,Kor03}}]\label{thm:kor}
Up to a fraction $o(1)$, the antichains of the Boolean lattice lie in
$\mathcal L_{m-1}\cup\mathcal L_m\cup\mathcal L_{m+1}$ for one such $m$,
and on each outer level every connected component for the above
adjacency has at most two vertices.
\end{theorem}
Here a lower unit is a minimal winner and a bundle is a connected
component. Use the classes $M_0(n)$ for even $n$ and $M_1(n),M_2(n)$
for odd $n$ in~\cite[Section~1.2, pp.~934--935]{Kor03}, dropping
the additional cardinality conditions.\footnote{In item~3 for $M_2(n)$
the Russian original, pp.~95--96, gives an upper cap where the
English translation gives a lower bound. We use only the bundle
condition in that item.}
The underlying enumeration is in the proof of Theorem~1
of~\cite{Kor81}, in particular the definitions on pp.~8 and~17,
Lemmas~14.5 and~14.11, the classes at (16.2) and (17.2) and the
conclusions on pp.~95 and~107. Complementing every element of an
antichain exchanges the two odd orientations. Theorem~2 on p.~7
alone gives a coarser window. We check overlap after relaxing the
conditions below.

For comparison, if $\psi(n)$ is the number of antichains and $Z(C_n,1)$
counts the antichains supported on levels $\floor{n/2}-1$ through
$\ceil{n/2}+1$, the quantitative enumeration theorem of Jenssen,
Malekshahian and Park~\cite[Theorem~1.7]{JMP} gives
$\psi(n)=(1+e^{-\Omega(n^2)}) Z(C_n,1)$. This window has four
levels for odd $n$. We use the more specific component information
and the single choice of orientation
in Theorem~\ref{thm:kor}. We do not need a numerical asymptotic
expansion of $\psi(n)$.

\subsection{From outer antichain elements to exceptional coalitions}

Call a winning $(m-1)$-set or a losing $(m+1)$-set a \emph{defect}.
Let $\Tcal_m$ consist of the functions with all sets below $m-1$
losing and above $m+1$ winning, with the component restriction of
Theorem~\ref{thm:kor} imposed on the defects. The shadow $\partial D$
of an outer set $D$ consists of all comparable $m$-sets. Write
$\partial E=\bigcup_{D\in E}\partial D$.

The description by actual lower winners and upper zeros is already
in Korshunov and Shmulevich~\cite[pp.~17--18 and Theorems~1--3]{KS00}
and~\cite[Section~1.6, Theorems~1.9--1.11]{Kor03}. Their special
classes lie in $\Tcal_m$. We include the change of counting variables
because we need a probability estimate for \emph{specified} defects
under the uniform law on the enlarged class. An upper minimal winner
is quite different from an upper defect. For example, at threshold
$m+1$ every $(m+1)$-set is a minimal winner and none is a defect.

\begin{lemma}\label{lem:typical}
The union of the $\Tcal_m$ has relative size $1-o(1)$. For fixed $m$
and a uniform choice in $\Tcal_m$, any $j$ specified distinct outer
sets are simultaneously defects with probability at most
$2^{-j\floor{n/2}}$.
\end{lemma}
\begin{proof}
For fixed outer elements $E$ of a three-level antichain, the lower
elements cannot be contained in the upper elements. Conversely this
condition is sufficient, and the central antichain elements can be
chosen freely outside $\partial E$. There are $2^{N-|\partial E|}$
choices. For prescribed defects $E$ the same formula holds. The lower
defects force their shadows to win and the upper defects force theirs
to lose. These requirements are compatible exactly under the same
noncontainment condition. Hence the two classes have the same count
for fixed $m$. The correspondence need not preserve the minimal winners
of a given function.

On either side two shadows intersect only for adjacent vertices and
then in one point. Opposite shadows are disjoint. Each shadow has at
least $h+1$ points, where $h=\floor{n/2}$, and meets at most one other shadow.
Each defect thus has at least $h$ points private to it in the
original family. These private sets are pairwise disjoint. In
particular there are at most $N/h$ defects. When $n$ is odd,
a function in both orientations has at most $N/h$ wins
on the lower middle level and at most $N/h$ losses on the upper
middle level. The remaining levels are fixed. The overlap has size at
most $(\sum_{i\le N/h}\binom Ni)^2=2^{O(N\log n/n)}=2^{o(N)}$. The analogous
antichain overlap also has at most $O(N/n)$ elements on each of
the two middle levels by the same shadow argument. There are at least
$2^N$ monotone functions, so the overlap and the two constant functions
are negligible. The count equality and Theorem~\ref{thm:kor} prove
the first assertion.

In the weighted enumeration of defect families with weights
$2^{N-|\partial E|}$, delete the $j$ specified defects from every
family containing them. Deletion preserves the component and
noncontainment conditions, is injective on this domain, and increases
the weight by a factor at least $2^{j\floor{n/2}}$. Summing proves the
second assertion.
\end{proof}

\begin{corollary}[Local sparsity]\label{cor:local}
For almost all access structures some orientation as above has at
most two defects in every Hamming ball of radius $n/100$.
\end{corollary}
\begin{proof}
There are $2^n$ centers and each ball has at most $2^{n h_2(1/100)}$
points. By Lemma~\ref{lem:typical}, the fraction with a bad ball in
one orientation is at most
$2^{n+3n h_2(1/100)-3\floor{n/2}}=o(1)$.
The sum of the two orientation sizes is at most twice the size of
their union. This transfers the estimate to the original probability
space.
\end{proof}

\subsection{Partitions that preserve the address}\label{sec:part}
For a partition $\mathcal P$ call a cell $C$ \emph{changed} by $A,B$
when $A\cap C\ne B\cap C$. A pair changing more than $t$ cells has
different projections after deleting any $t$ cells. Notice that
$|A\triangle B|=t+2|A\sm B|\ge t+2$ for a positive gap $t$.
For earlier uses of lists of partitions with simultaneous guarantees see~\cite[Lemma~4.5]{ABFNP19} and~\cite[Lemma~5.7]{ABNP20}. Here each retained pair must still differ after any $t$ cells are deleted.

\begin{lemma}[Many useful projections]\label{lem:trials}
Let $(\A,\B)$ be a fixed-size partial problem of gap $t\in\{1,2\}$.
Suppose one designated side has at most two members in every ball
of radius $n/100$. There are $u=O(\log(n+1))$ partitions into a
constant number of cells, with $u$ positive and even, for which the following holds. Keep the designated side
in every trial. Each member of the opposite side can be kept in at
least $u/2$ trials so that every retained pair changes more than $t$
cells in that trial.
\end{lemma}
\begin{proof}
Use balanced partitions into 1024 cells, so a union of two cells has
size less than $n/100$ for all large $n$. For any at most eight
specified elements, a random such partition puts them in distinct
cells with probability greater than $3/4$. Indeed the collision
probability of a pair is at most $(\ceil{n/1024}-1)/(n-1)$ and
there are at most 28 pairs. For $u$ independent partitions,
Hoeffding's inequality~\cite[Theorem~1, (2.3)]{Hoeffding} and a union bound over
$O(n^8)$ choices give, for sufficiently large even
$u=\Theta(\log(n+1))$, a fixed list separating every such set in at
least half the trials. For a member on the opposite side, select
$t+2$ differences with each of its at most two nearby partners.
Keep it when the union of the selected elements is separated.
A distant difference cannot be covered by $t$ cells. Finitely many
small $n$ can use singleton cells.
\end{proof}

We will also use the following quantitative variant to give an
explicit constant. It requires only typicality, with the list of
partitions fixed before the structure is sampled.

\begin{lemma}[Eight cells]\label{lem:eight}
For almost all structures the conclusion of Lemma~\ref{lem:trials}
holds with eight cells simultaneously for every positive gap within
the three layers, designating a defect side.
\end{lemma}
\begin{proof}
For $t=1,2$, the probabilities that $t+2$ specified parties occupy
at most $t$ of eight balanced cells tend to $8/8^3$ and
$(8+14\binom82)/8^4=400/4096$, respectively. Both are below $1/8$.
Fix a common $u=O(\log(n+1))$ divisible by eight and a list in
which each such tuple fails
in at most $u/8$ trials, by the same concentration argument.
For any $H$, at most $u\binom82 2^{2\ceil{n/8}}$ sets differ from $H$
only inside two cells of some trial. By the deletion estimate the
fraction in one orientation with any $H$ having five distinct defects
among these candidates is at most
\[
 2^n\left(u\binom82 2^{2\ceil{n/8}}\right)^5
                    2^{-5\floor{n/2}}=2^{-n/4+O(\log\log n)}.
\]
For each member opposite the defect side, there are thus at most four
partners that can cause failure in any trial. Choose $t+2$ differences
for each. Their bad trials together number at most $u/2$. A positive
gap here always has a defect side. Taking both orientations into
account as in Corollary~\ref{cor:local} proves the assertion. The
same event works for all choices of witnesses and for every secret
length and tradeoff parameter below.
\end{proof}

\section{From distributed INDEX-CDS to perfect secret sharing}\label{sec:bit}
Let $C(n)$ be as in~\eqref{eq:intro}, and put
$K(n)=C(n)+n\log(n+1)$. In this section all partial schemes share one
bit. A \emph{gate} for a payload means a sharing of that payload
with a specified family of sets that can open it. On every set that
cannot open it the entire gate view must have a law independent of
the payload.

\subsection{One arbitrary layer}
The present and absent messages below are the delivery rule of
Beimel, Kushilevitz and Nissim~\cite[Theorem~7.10]{BKN18}.
They mask the secret by a threshold-shared bit. We can make the
table reject every smaller set, replicate the database slot and
charge the individual lengths. See also the delivery of a null
message in~\cite[Figure~2 and Lemma~4.4]{ABFNP19} and the
zero-margin case of~\cite[Lemma~6.2]{Note120}.

\begin{proposition}\label{prop:one}
Every single slice admits a scheme with $M=O(K(n))$.
\end{proposition}
\begin{proof}
For the critical size $a$ form the public table accepting precisely
the winning $a$-sets. The dealer runs the senders on a single common
tape, computing $T$ and \emph{both} messages of each address holder.
Every party receives $T$, party $i$ receives $P_i(1)$, and $P_i(0)$ is
shared at threshold $a$ among the other parties, with fresh coins for
each payload. An impossible threshold distributes nothing. Independently
share the bit at threshold $a+1$ if $a<n$.

A winning $a$-set obtains its accepting transcript, and larger sets
use the last threshold. A losing $a$-set sees exactly one message per
address holder and the database message, together with gate shares.
A smaller set sees at most the corresponding subtranscript for its own
address, which also rejects. Conditional on all CDS payloads, each
closed gate has a fixed view law and each open gate can be simulated
from its one payload. Independent coins give the product of these
laws. Marginalizing the rejecting CDS transcript and then simulating
proves joint privacy. The last threshold is independently private.
With $c_j$ the length of holder $j$'s fixed slot, the charge to
party $i$ is at most
\[
 |T|+c_i+\sum_{j\ne i}e\ceil{c_j/e}+e
 \le C(n)+ne,\qquad e=\ceil{\log(n+1)} .
\]
In particular $i$ pays for just one version of its own message.
\end{proof}

For an equal-size partial problem the same construction works without
the final threshold. In a width-$w$ multislice split winners and losers
by size inside $[k,k+w]$, with one additional class on each side for
larger winners and smaller losers, respectively. Use a threshold when
the winners are larger. Lemmas~\ref{lem:compose} and~\ref{lem:van}
already give $O_w(n^w K(n))$ bits for fixed $w$. To reduce this cost
we will replace the choice of $t$ parties by a choice of at most $t$
cells.

\lead{Comparison with earlier multislice constructions}
For layers $a,\ldots,b$ with $1\le a<b\le n$, the one-bit
bounds of Applebaum and Nir~\cite[Lemma~4.5]{AN21} and Beimel,
Farr\`as, Lasri and Nir~\cite[Theorem~5.5]{BFLN24} are, respectively,
\[
 2^{o(n)}\sum_{i=a}^b\binom bi
 \quad\text{and}\quad
 2^{o(n)}\sum_{i=n-b}^{n-a}\binom{n-a}i .
\]
The subexponential factors need not be polynomial. For a single
high layer $n-k$, $1\le k\le n/2$, the omitted-party construction
of~\cite[Remark~2.5, Lemma~3.4 and Theorem~3.5]{BFLN24} uses
$O(kn\max\{\log n,c_{\rm CDS}(k,n)\})$ bits per party for
$k$-sender messages of length $c_{\rm CDS}(k,n)$ on local inputs
in $[n]$, giving $kn\,2^{\widetilde O(\sqrt{k\log n})}$ bits.

A useful boundary case is the forbidden graph of
\cite[Section~7, Definitions~4--5 and Lemma~2]{BIKK14}. It rejects
all singletons and the specified pairs and accepts all triples.
Here edges denote forbidden pairs. In the CDS correspondence for
bipartite graphs~\cite[p.~4]{BFMP17}, edges denote authorized pairs.
A graph access structure in~\cite{BF} accepts sets containing an edge. For forbidden graphs, Ragavan~\cite[Lemma~10.16 and
Corollary~10.20]{Rag26} gives $2^{O((\log\log n)^2)}$ bits. The
cut reduction there and in~\cite[Theorem~2.2]{LVW17} already gives
polylogarithmic shares when combined with~\cite{BV}.
Indeed split a bit additively across the $O(\log n)$ cuts given by
binary vertex names. Use fresh randomness for each cut. Within a
cut use two-input CDS for a nonedge
across the cut, with a dummy rejecting vertex on each side, and
share that piece independently at threshold two within each side.
Give each vertex only its own local CDS message and its threshold
share. A nonedge or triple obtains every piece. A forbidden pair has
a separating cut on which it sees a rejecting view and no open
threshold. A singleton's one message is a marginal of a rejecting
transcript with the dummy counterpart. Thus at least one summand
is hidden. This deduction uses $O(\log^{25}(n+1))$ bits with
the $O(m^{24})$ two-input bound in~\cite{BV} at $m=\ceil{\log(n+1)}$,
independently of the typical middle-layer argument.

\lead{What follows from the deletion recursion}
Here is a useful consequence of the proof of~\cite[Lemma~6.2]{Note120}
given a bitwise protocol of total cost $C(n)$. On a restricted ground
set $P$, fix the desired winning size $j$ and require privacy for
losers of sizes at most $j+v$. Start at $v=k+w-j$.
At $v=0$, use the construction of Proposition~\ref{prop:one}
for $e$ independent bits of a field element, setting omitted address
bits to zero, where $e=\ceil{\log(n+1)}$. Equivalently use just
the table on $P$, rejecting all but the winning $j$-sets.
Pack all $e c_i$ bits of each absent slot together.
The per-party cost is $O(eC(n)+ne)$.

For $v>0$ and $|P|>j$, share the element at threshold $|P|-j$
among indices $i\in P$, then share piece $i$ recursively on
$P\sm\{i\}$ at margin $v-1$, with fresh coins. A winning $j$-set
opens the pieces indexed by its complement. A losing set $B$
has inner view $B\sm\{i\}$, again losing by monotonicity. The only
potentially unprotected views can occur for $|B|=j+v$ and $i\notin B$. The
$|P|-j-v$ corresponding pieces are jointly private. Given these
pieces simulate those views by running their dealers, and sample
each other view with dummy data. Conditional independence and
averaging prove joint privacy. With no winners send nothing, and
for $|P|=j$ a winning full set can use an all-party threshold.
Each recursion level costs at most a factor $n$. Combining the
$w+1$ winning sizes and a top threshold, then restricting the input
to two field elements, costs
$O_w(n^w(C(n)+n)\log(n+1))$ bits.

Thus polynomiality already follows conditionally from that recursion.
For width two and $C(n)\ge n\log(n+1)$, the typical bound below
saves a factor $n^2$ in these estimates. The improvement comes from
controlling which absent messages open on a larger losing set.

\subsection{A common partition argument for the two constructions}
For a positive gap $t$ let $m_t$ be the least power of two strictly
larger than $t$. For a cell $C$ of a partition $\mathcal P$ put
$d_C=|B\cap C|-|A\cap C|$. We use the identity
\begin{equation}\label{eq:parity}
 [Z^h](1+Z)^d=\binom{d\bmod m_t}{h}\pmod 2
 \qquad (0\le h\le t,\ d\in\mathbb Z).
\end{equation}
Indeed $(1+Z)^{m_t}=1$ modulo $Z^{t+1}$ in characteristic two, so
negative exponents cause no problem.

\begin{definition}\label{def:good}
A partition is suitable for $(\A,\B)$ at gap $t$ if for every pair
$A,B$ there are integers $h_C\ge0$ of sum $t$ with
$\prod_C\binom{d_C\bmod m_t}{h_C}$ odd, whose positive support is
a proper subset of the changed cells.
\end{definition}

For gap one, suitability is equivalent to changing at least two
cells. For gap two, if exactly two cells change, suitability holds
unless both differences equal $1$ modulo four. Indeed a single
cell can carry two units precisely for residues two and three,
and the differences sum to two.

Changing more than $t$ cells suffices. Indeed summing these products
over all allocations gives $[Z^t](1+Z)^{\sum_C d_C}=1$ in $\bit$.
A nonzero product uses at most $t$ changed cells.

\begin{lemma}[Projection with fixed counts]\label{lem:project}
A suitable partition into $R$ cells gives an identity of the form
\eqref{eq:unit} over $\bit$ with at most
$\binom{R+t-1}t m_t^{2t}$ terms. For each term, on its two supports
there is a list of at most $t$ cells with union $U$ such that
\begin{enumerate}[label=\textup{(\alph*)}]
\item the winner and loser projections on $I=[n]\sm U$ are disjoint,
\item the counts on the listed cells are fixed modulo $m_t$, say
$a_C$ and $b_C$ respectively, and
\item in any binary extension of order greater than $t$, weights
$\gamma_C$ can be chosen so that
\begin{equation}\label{eq:phi}
 \Phi(X)=\prod_{C\ \mathrm{listed}} (1+\gamma_C X)^{b_C-a_C}
                 \pmod{X^{t+1}},\qquad [X^t]\Phi(X)\ne0 .
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
Expand the sum over allocations above. For each allocation, tabulate
the two tuples of count residues on its positive support. Each pair
of tuples with odd product contributes the product of its two
indicator functions. This gives the identity and term count.

For each term, minimize the support size over allocations of total
$t$ confined to the original support and giving an odd product for
the fixed residues. Break ties by a fixed rule. We keep both
original indicator functions, including their restrictions on cells
no longer used. Only the list of cells to be removed is shortened.
List the positive cells of the minimizing allocation. Each listed
cell has nonzero count difference modulo $m_t$. If the two projections
agreed, the changed cells would be precisely the listed cells.
Definition~\ref{def:good} would give a valid allocation on fewer of
them, a contradiction. When both supports are nonempty this also implies $I\ne\varnothing$. Finally the coefficient of $X^t$, viewed as a
polynomial in the weights, has the monomial $\prod_C\gamma_C^{h_C}$
with coefficient one. Its individual degrees are at most $t$. The
univariate root bound applied successively gives the required weights.
\end{proof}

\subsection{Protecting the absence messages}
Fix a term of Lemma~\ref{lem:project} with two nonempty supports,
which we again denote by $\A,\B$. Let $a$ be the winning size. Use
as address the characteristic vector on $I$. The public table accepts
exactly the projected winners. Thus the losing addresses reject.
Give $P_i(1)$ directly to party $i$ for $i\in I$. We need a gate
for $P_i(0)$ that opens to $A$ missing $i$ and stays closed to $B$
containing $i$. No requirement is imposed on this gate for the
other two cases.

\begin{lemma}[Absence gate]\label{lem:gate}
Under the conditions of Lemma~\ref{lem:project}, a $c$-bit payload
for this gate costs $O_t(c+\log(n+1))$ bits per party.
\end{lemma}
\begin{proof}
Choose a binary extension $\K$ of order $Q>(t+1)n+t$ minimal among
powers of two. Put $\gamma_j=\gamma_C$ on each listed cell and
zero elsewhere. Choose pairwise coprime polynomials
\[
 g_j(X)=X^{t+1}+\gamma_j X+\theta_j .
\]
Each previously chosen polynomial forbids at most $t+1$ constants,
one per distinct root over the algebraic closure.

\lead{Opening test}
Let $D=(t+1)(n-a)$ and let $P^*(Z)=Z^DP(1/Z)$ for a monic degree-$D$
polynomial $P$. Write $\mathcal J=\{rt+s(t+1):r\ge0,\ s\ge1\}$,
with integer indices. At every offset from zero through $t^2$ outside
$\mathcal J$ prescribe the coefficient of $P^*$ to be the corresponding
coefficient of
\[
 \prod_C (1+\gamma_C Z^t)^{|C|-a_C}.
\]
All products indexed by $C$ here are over the listed cells. A coalition
$H$ passes if some such $P$ is divisible by
\[
 Q_H=\prod_{j\in [n]\sm(H\sm\{i\})}g_j .
\]
These indices are exactly the missing blocks, since party $i$
never receives a block. If $i\notin A$, take $P=Q_A$.
In its reversal, every term involving a $\theta_j$ has exponent in
$\mathcal J$, and~\eqref{eq:parity} handles the other terms.

If $i\in B$, the monic quotient $P/Q_B$ would have degree
$(t-1)(t+1)=t^2-1$. Reverse all factors at their own degrees.
In the ring of series supported on the semigroup generated by $t,t+1$,
truncated through degree $t^2$, the terms supported on $\mathcal J$
form an ideal. Both $P^*$ and $Q_B^*$ belong to this ring, the latter
is a unit, and the additional absent index $i$ has weight zero.
Indeed, offsets outside the semigroup are prescribed zero and
the inverse is supported on the semigroup by geometric expansion.
In the quotient by the ideal the only surviving offsets are
$0,t,\ldots,t^2$. No $rt$ with $0\le r\le t$ belongs to
$\mathcal J$, by reduction modulo $t$. Dividing the prescribed
product by $\prod_C(1+\gamma_C Z^t)^{|C|-|B\cap C|}$ there
gives $\Phi(Z^t)$ by~\eqref{eq:parity}. By~\eqref{eq:phi}
the reversed quotient would have a nonzero coefficient at $t^2$,
contrary to its degree.

\lead{Shares and privacy}
The residue vectors $(P\bmod g_j)_j$ in the opening test form a
nonempty affine space $v+W$. For nonemptiness one can use the product
of the $g_j$ outside any winner, independently of $i$. The space
excludes zero by coprimality and $D<(t+1)n$. For each packed field
symbol $\sigma$ choose $z$ uniformly in $W^\perp$ subject to
$\pair{z,v}=\sigma$. Give party $j\ne i$ the $j$th block of $z$,
consisting of $t+1$ symbols. Party $i$ gets no block.
A passing coalition has a representative in $v+W$ supported on its
available blocks. Its inner product with $z$ gives $\sigma$.
If no such representative exists, the projection of $v$ onto the
missing blocks is outside the projection of $W$, since otherwise
one could cancel those blocks in $v+W$. Extend a basis of the
projected space by the projected $v$ and then to a full basis.
The coordinate functional of that added vector, extended by zero
on available blocks, lies in $W^\perp$ and takes value one on
$v$. Translating by a multiple of that functional changes the payload
without changing the view. This proves perfect privacy and the cost
bound. With $e=\log Q$ the charge is at most
$(t+1)e\ceil{c/e}=O_t(c+\log(n+1))$ bits per party, using
independent coins across packed symbols.
\end{proof}

\begin{theorem}[One-bit reduction]\label{thm:reduce}
For fixed $w$, the maximum share length of any width-$w$ multislice is
$O_w(n^w K(n))$. It is $O_w(R^w K(n))$ if each positive gap has a
suitable partition into at most $R$ cells, possibly different for
each pair of sizes. For almost all structures it is
$O(K(n)\log(n+1))$.
\end{theorem}
\begin{proof}
Fix a term with both supports nonempty. Use a fresh CDS tape
for the term, compute both variants on it, replicate $T$ and apply
the direct and gated deliveries above with independent gate coins.
Each supported winner obtains $P_i(1)$ for present indices and
can open $P_i(0)$ for absent indices, giving its accepting transcript.

For any supported loser $B$, take the \emph{single} address
$y=\1_{B\cap I}$ on $I$. It rejects by Lemma~\ref{lem:project}.
If $i\in B\cap I$ the direct message agrees with $y_i$ and the
gate is closed. Otherwise the direct message is absent and any
opening agrees with $y_i=0$. Draw a rejecting transcript at $y$
for a dummy bit and retain $T$ and the visible direct messages.
For every passing gate sample the view of $B$ by running the gate
dealer on its corresponding transcript entry. For every closed
gate do this on a zero payload. Indeed, conditional on all CDS
messages these independent simulations have exactly the gate view
laws, by Lemma~\ref{lem:gate}. Their product depends only on the
indicated transcript. Integrating over its secret-independent law
proves privacy of the whole term. No joint guarantee for two
different addresses is needed.

The charge per party for this term is at most
$|T|+O_t(\sum_{i\in I} c_i+n\log(n+1))=O_t(K(n))$.
Lemma~\ref{lem:compose} gives $O_t(R^tK(n))$ for the pair. Use
singleton cells for the general bound and split by sizes as above,
omitting empty classes. This proves the first two assertions.

Use Corollary~\ref{cor:local} and Lemma~\ref{lem:trials} for the last
bound. In every positive gap designate a defect side. Assign each
member of the other side to one trial in which it is retained.
If that side consists of winners, share the same bit independently
across nonempty classes. If it consists of losers, use a uniform
additive split, protecting a summand in its assigned class.
Each of the resulting $O(\log n)$
problems has a suitable partition with constantly many cells.
There are only constantly many size pairs.
\end{proof}

\begin{corollary}[A condition on nearby pairs]\label{cor:near}
In a fixed positive gap $t$ join $A,B$ if
$|A\triangle B|\le n/100$. If this bipartite graph has degeneracy at
most $D$, the pair admits a one-bit scheme of maximum length
$O_t((D+1)^{2+t/2}\log^2(n+1) K(n))$.
\end{corollary}
\begin{proof}
Order the vertices with at most $D$ earlier neighbors each, by reversing
a minimum-degree deletion order. Put $R=\ceil{c_t\sqrt{D+1}}$.
If $R>n$ use singletons. Otherwise no $t$ cells of a balanced partition
cover more than $2tn/R\le n/100$ parties for large enough $c_t$.
For any fixed $t+2$ elements, a random balanced partition puts them
in at most $t$ cells with probability at most
$\binom Rt(2t/R)^{t+2}\le 1/(e^2(D+1))$, by sampling without replacement.

Take an $h$ by $h$ array of independent partitions with
$h=\ceil{c'_t(D+1)\ln(n+1)}$. In each row or column, for each given
tuple, the probability of at least $\ceil{h/(D+1)}$ failures is at most
$\binom hs(e^2(D+1))^{-s}\le e^{-s}$, where
$s=\ceil{h/(D+1)}$. A union bound over
$2h\binom n{t+2}$ tests succeeds, since $R\le n$ implies $D=O_t(n^2)$.
Fix $t+2$ witnesses in the difference of each edge. In the prescribed
order give winners row indices and losers column indices. Each earlier
neighbor forbids at most $s-1<h/(D+1)$ indices, so a choice remains.
The bound holds for every tuple in every row and column of the
fixed array, even when that row or column was chosen adaptively.
Every edge now changes more than $t$ cells in its assigned partition,
and distant pairs do so by size. Split by rows and columns and use
the per-pair bound of Theorem~\ref{thm:reduce} at cost $O_t(h^2R^t K(n))$.
\end{proof}

\subsection{The communication bound and the exponent}
\begin{theorem}[Distributed lookup]\label{thm:lookup}
For a database of $2^m$ bits and any partition of an $m$-bit address
among $1\le k\le m$ holders there is a perfect one-bit CDS with total
communication and shared fair bits each at most
\[
 O\big(m^{3+\Delta}\log^{262}(m+2)\big),\qquad
 0.2839379820988<\Delta<0.2839379820990 .
\]
Each address holder computes its message from its block and the
common tape alone.
\end{theorem}
\begin{proof}
See Appendix~\ref{sec:cds}. In particular,
Section~\ref{sec:publish} treats one bit per sender,
Section~\ref{sec:correct} proves exact disclosure, and
Section~\ref{sec:count} sums over all senders.
\end{proof}

Conversely the two-input setting follows by taking $k=1$. For a
public predicate $f(x,y)$ on two $m$-bit strings, Alice and the
referee locally form $D_z=f(x,z)$. Both costs are unchanged. This
specialization makes no local running-time assertion.

Apply the bound uniformly for $m\le n$. In Theorem~\ref{thm:reduce}
the additive $n\log(n+1)$ in $K(n)$ is absorbed by this upper bound.
There are constantly many size pairs, each using $O(\log(n+1))$
partitions with constantly many cells. Hence
\[
 M=O\big(n^{3+\Delta}\log^{263}(n+2)\big).
\]
By Lemma~\ref{lem:cert} the exact difference of the exponents is
\[
 \rate-(3+\Delta)
 =\frac{10953033013767119}{10^{28}}>10^{-12}.
\]
Since $263\log\log(n+2)-10^{-12}\log n\longrightarrow-\infty$,
the logarithmic factor is $o(n^{10^{-12}})$. This proves
$M=O(n^{\rate})$ and $M_{\rm tot}\le nM=O(n^{4.2839379821})$,
as asserted in Theorem~\ref{thm:main}(i).

\section{Multilinear secret sharing with constant information ratio}\label{sec:long}

For a long secret it would be expensive to give every party a share
of a separate absence message for every other party. Instead, we
arrange for the identities of the parties present to act directly on
the masks. The dealer distributes remainders of one polynomial. The
product of the divisors for the parties in a coalition implements
all their address choices at once.

\subsection{One relation from a set of remainders}
Let $\K=\F_Q$ have characteristic two and let $\V$ be a finite-dimensional
vector space over $\K$. Fix commuting linear maps $T_i$
of $\V$ satisfying $T_i^2=\id$, and put $T_H=\prod_{i\in H}T_i$.
Consider a linear space $\mathcal P$ of vector polynomials of degree
at most $D$ on which the endpoint map
$P\mapsto (P(0),[Z^D]P)$ is onto $\V^2$.

\ruletitle{Distributing a pair of endpoints $(R,S)$}
Choose $P\in\mathcal P$ uniformly with constant coefficient $R$
and coefficient $S$ at degree $D$. Give party $i$ the coefficients
of $P\bmod g_i$, for a public operator polynomial $g_i$ of degree
$b$ with invertible leading coefficient. Division subtracts multiples
of $g_i$ acting on vector coefficients, starting at the highest degree.
\ruleend

\begin{lemma}[Endpoint relation]\label{lem:endpoint}
Suppose the endpoint pairs of the polynomials in $\mathcal P$ with
zero remainders on $H$ are precisely
$\{(v,\lambda_H T_Hv):v\in\V\}$, for a known nonzero $\lambda_H$.
Then $H$ can recover
\begin{equation}\label{eq:end}
                      S+\lambda_HT_H R ,
\end{equation}
and its whole view can be simulated from this vector.
\end{lemma}
\begin{proof}
Write $E_0$ for the endpoint map, $D_H$ for the stacked remainder
map and $U_H(R,S)=S+\lambda_H T_H R$. In characteristic two the
hypothesis is $E_0(\ker D_H)=\ker U_H$. Solve the received equations
for any consistent polynomial. Two such solutions differ in $\ker D_H$,
so applying $U_H E_0$ gives the same answer for every solution.
Conversely, endpoint pairs with the same answer differ by the endpoints
of a zero-view polynomial. Adding that polynomial bijects their two
sampling fibers while fixing the whole view. A simulator chooses endpoints
$(0,U_H(R,S))$ and samples in this fiber. Conditional on any list
of endpoint pairs the fresh polynomial coins make the view laws multiply.
Each factor depends only on its answer. Averaging gives joint simulation
even for correlated endpoints.
\end{proof}

\lead{A layer of size $a$}
Use all polynomials of degree at most $D=a$, and set
$g_i=1+\alpha_i T_i Z$ for distinct nonzero $\alpha_i\in\K$.
Here and below we identify scalars with scalar operators.
The squares $g_i^2=(1+\alpha_i Z)^2$ are pairwise coprime scalar
polynomials. Scalar B\'ezout identities imply comaximality of the
$g_i$ in the commutative algebra generated by the operators and $Z$.
Consequently, vanishing of all remainders on $H$ is equivalent to
divisibility by $Q_H=\prod_{i\in H}g_i$. Indeed for two comaximal
factors multiply a B\'ezout identity by $P$ and use the other
divisibility in each summand. The product of any subset of the
factors is comaximal with each remaining one, by multiplying the
individual identities. Iteration proves the claim. The product
has invertible leading coefficient, so multiplication by it
adds $|H|$ to the degree of any nonzero multiplier.

For $|H|=a$ the kernel consists of $Q_H v$ and the lemma applies
with $\lambda_H=\prod_{i\in H}\alpha_i$. For $|H|>a$ the polynomial
is determined uniquely. For $|H|<a$, the multiplier of $Q_H$ has
degree allowance $a-|H|\ge1$ so its two extreme coefficients can
realize every endpoint pair. The translation argument gives a
view independent of both endpoints in this case.
For example, when $a=2$ the share for $R+MZ+SZ^2$ is
$R+\alpha_i^{-1}T_iM+\alpha_i^{-2}S$. Two such shares yield the
relation $S+\alpha_i\alpha_jT_iT_jR$.

\subsection{A first choice of endpoints giving ratio four}\label{sec:four}
Let $f$ be the membership function on the $a$-sets extended to a
nonconstant Boolean function on $\bit^n$. Constant layers can also be
handled by a threshold. Let $\Omega$ consist of all Boolean functions
on $\bit^n$. On $\V=\K^\Omega$ use the permutations
\[
 (\tau_y g)(z)=g(z+y),\qquad (T_i v)[g]=v[\tau_{e_i}g].
\]
The product for $H$ translates by $y=\1_H$. Independently put uniform
symbols in $R[g]$ for $g(0)=0$, and zeros elsewhere. To form $S$
we use predicate pairs, as in the amortized CDS of Applebaum and Arkis~\cite[Theorem~3.8]{AA}. Set $h=1+f$
in the binary space of functions. For each coset of the span of
$1,h$, fix a representative $g$, take one secret symbol $\sigma$
and two independent uniform pads $u,v$, independently of $R$ and
all other cosets. Set
\[
\begin{array}{c|cccc}
 \text{label}&g&g+h&g+1&g+1+h\\\hline
 S&u&\sigma+u&v&\sigma+v
\end{array}
\]
and distribute $(R,S)$ by the preceding rule.

Since $f$ is nonconstant, the span has dimension two over $\bit$.
At size $a$, $g\mapsto\tau_y g$ is a permutation and
$(\tau_y g)(0)=g(y)$. By Lemma~\ref{lem:endpoint} the view is
equivalent to $S[g]$ for $g(y)=1$ and independent
uniform symbols on all other labels. If $f(y)=1$ then $h(y)=0$,
so the set sees one complete pair in each coset and recovers
$\sigma$ by addition. If $f(y)=0$ the set sees one entry of each
pair. The two independent pads make them jointly uniform for every
$\sigma$. These laws multiply across cosets, independently of the uniform symbols supplied by $R$. Larger sets recover $S$ and smaller sets see nothing about
the endpoints. Thus for $Q>n$ we have a binary multilinear scheme
of ratio four with block length $2^{2^n-2}\log Q$ bits. Here four
is the number of share symbols per secret symbol, obtained via the
remainders. In~\cite[Corollary~3.10]{AA} it bounds a CDS message
per sender. To shorten
the block, we next replace the set of labels by a vector space of
seeds.

\subsection{Packing secret symbols on a line}\label{sec:pack}
We give a specialized form of the packed interpolation method in
the companion paper of Beimel and Lasri~\cite[Sections~3--4,
Protocol~3 and Proposition~4.1]{BL}. There each of two senders
pays $q$ symbols per $p$ packed symbols per seed. State transfer
in~\cite[Section~8, Lemma~8.1 and Protocol~4]{BL} moves a vector
through extra address holders. For local alphabet size $u$ and
$k$ senders the unbalanced block multiplier there is $u^{k-2}$.
Here the coalition implements the product through its remainders.
We need an endpoint realization and two rows with matching scalars.
The relevant feature is that a translation of the seed transforms
two correlated masks into evaluations at exactly the same point.

Let $I$ be a set of retained parties. Write $y=\sum_{i\in H\cap I}e_i$
and let $E:\bit^n\to\K^r$ be a binary linear injection. Denote
$E(y)$ by $z$. The prescribed winners and losers have disjoint
addresses, and we take $f$ to be a Boolean table on the encoded
addresses agreeing with these decisions. Let $p\ge1$. Suppose a
polynomial $F$ of total degree at most $m$ has, for each such $z$
and each $v\in\K^r$, the property
\begin{equation}\label{eq:line}
 F(z+T(v-z))\equiv f(z)B_{z,v}(T)\pmod{T^p},
 \qquad B_{z,v}(0)\ne0 .
\end{equation}
All data except the secret and dealer coins are public. Put $q=m+p$
and take $q$ distinct nonzero nodes $t_j\in\K$. Let $J:\K^q\to
\K[T]/(T^p)$ interpolate a polynomial of degree below $q$ and
reduce it modulo $T^p$.

\ruletitle{Packed sharing}
\textit{Secret.} For each $v\in\K^r$, take a polynomial $H_v(T)$ of
degree below $p$, using its $p$ coefficients as secret symbols.

\textit{Coins.} Choose independent uniform functions
$W_j:\K^r\to\K$, and independently choose $V_v$ uniformly in
$\ker J$ for each $v$.

\textit{Shares.} At node $j$ use $\V=\K^{\K^r}$. For $i\in I$ let
$T_i$ act on an array by translating its argument by
$(t_j^{-1}-1)E(e_i)$. For $i\notin I$ use the identity. Distribute
the following two rows by the endpoint rule, using the same public
divisors in both rows and independent polynomial coins in every use.
\[
\begin{array}{c|cc}
  & S(v)&R(v)\\ \hline
 1 & H_v(t_j)& W_j(t_jv)\\
 2 & V_{v,j}& F(t_jv)W_j(t_jv)
\end{array}
\]
The share is the list of all $2q$ remainders.
\ruleend

\begin{lemma}[Packed sharing]\label{lem:pack}
Whenever the endpoint relation holds on both prescribed families,
the protocol solves the partial problem. With remainder degree
below $b$ its maximum ratio and block length in bits are
\begin{equation}\label{eq:block}
 \rho=b\rho_*,\qquad \rho_*=\frac{2q}{p},\qquad
 \Lstar=pQ^r\log Q .
\end{equation}
For one ordinary layer the same protocol solves the full slice.
\end{lemma}
\begin{proof}
Translations commute and square to the identity. Their product
translates by $(t_j^{-1}-1)z$. Write $z_j=t_jv+(1-t_j)z$.
At a node the same $\lambda_H$ occurs in both rows (we suppress any node dependence).
The two recovered arrays for $H$ are
\[
 X_j(v)=H_v(t_j)+\lambda_H W_j(z_j),\qquad
 Y_j(v)=V_{v,j}+\lambda_H F(z_j)W_j(z_j).
\]
The two copies of $\lambda_H F(z_j)W_j(z_j)$ cancel in
$Y_j(v)+F(z_j)X_j(v)$ in characteristic two.
Applying $J$ over $j$ gives $f(z) B_{z,v} H_v\bmod T^p$ since
$J(V_v)=0$ and the degree of the product on the line is at most
$m+p-1=q-1$. On acceptance, invert $B_{z,v}$ modulo $T^p$ to
recover all of $H_v$.

For any fixed secret, $X$ is jointly uniform because $v\mapsto z_j$
is bijective for every $j$ ($t_j\ne0$), the scalars are nonzero
and the tables are independent. The kernel vectors remain independent
of this entire array.
On rejection $(F(z_j)H_v(t_j))_j$ belongs to $\ker J$ by~\eqref{eq:line}.
Thus the shift of $V_v$ by this vector preserves its uniform
law, jointly for all $v$. Given $X$, one can generate $Y$ by adding independent
uniform kernel vectors, one per $v$, to $(F(z_j)X_j(v))_{j,v}$.
Lemma~\ref{lem:endpoint} now simulates the entire list of shares.
On a single slice, smaller sets have endpoint-independent views
and larger ones recover all endpoints and hence the secret by
interpolation. Counting $2bq Q^r$ symbols per share proves~\eqref{eq:block}.
\end{proof}

\lead{Obtaining the polynomial from a code}
We adapt the product of letter indicators from~\cite[Section~4.4]{BL}.
Using binary linear forms in the original variables preserves the
additive address map.
Use $r=n$ and the natural inclusion $E$. Extend $f$ arbitrarily to
$\bit^n$ if needed. Let $C$ be an $m$ by $n$
binary matrix defining a linear code of minimum distance at least $p$,
where distance is required on binary inputs. Evaluate the same matrix over $\K$. Take
\[
 I_x(Z)=\prod_{i=1}^m(1+(CZ)_i+(Cx)_i),\qquad
 F(Z)=\sum_{x\in\bit^n} f(x) I_x(Z).
\]
At $y$ each summand other than $x=y$ has at least $p$ vanishing
factors. This gives~\eqref{eq:line} with $B_{y,v}(T)=I_y(y+T(v-y))$,
whose constant term is one. For $m=8n$ and $p=2n$ a random matrix
fails with probability at most $2^{n-m(1-h_2(1/4))}<1$, by testing
all nonzero binary inputs. For each such input the image is a uniform binary $m$-vector, and $h_2(1/4)<7/8$. This gives ratio ten. More generally,
fix $0<\delta<1/2$ and take $p=\floor{\delta m}$ with $m$ a sufficiently
large constant times $n$. The same bound using $h_2(\delta)$ applies.
Choose $\delta$ with $2+2/\delta<6+\eps/4$, then take $m$
large enough that $2+2m/\floor{\delta m}\le6+\eps/2$ and the
failure bound is below one. This proves the following.

\begin{theorem}[Single slices]\label{thm:single}
Every single slice has perfect binary multilinear schemes of ratio
four on the blocks of Section~\ref{sec:four}, and for each fixed
$\eps>0$ of ratio at most $6+\eps$ on blocks of
$2^{n\log n+O_\eps(n)}$ bits. The latter assertion also holds for
every sufficiently large length above a threshold of this order.
\end{theorem}
Indeed take a power $Q$ of two exceeding $\max\{q,n\}$ with
$Q=\Theta_\eps(n)$. The $q$ distinct nonzero nodes and $n$
distinct nonzero divisor parameters may reuse the same elements. Repeating a block independently and padding its last copy
with zeros multiplies the ratio by at most $1+\Lstar/L$. Starting
with $\eps/2$ gives the asserted all-length version. The translations
in the packed protocol are part of the divisors for the single share
of a party at each row. This is where we avoid an extra factor $n$.

\subsection{Two different sizes with the same endpoint relation}\label{sec:gap}
Consider one term of Lemma~\ref{lem:project} with nonempty lists
of winning $a$-sets and losing $(a+t)$-sets, where $a,t\ge1$.
Use the listed cells, $U,I,a_C,b_C,\gamma_C$ and $\Phi$ of that
lemma. On $U$ take $T_i=\id$, and on $I$ allow any commuting
involutions. We require $\lambda_H=1$ for every promised coalition.

\begin{lemma}[Divisors for two sizes]\label{lem:gap}
If $Q>nb$ for $b=(2t+2)^2$, there is a polynomial space and a
system of degree-$b$ divisors giving the endpoint relation on
both families.
\end{lemma}
\begin{proof}
Put $c=2t+2$, $x=b-c$ and $D=(a+t)b$. The powers of $Z$ with
exponents $x,b-1,b$ will record the counts, permit coprimality,
and apply the operator, respectively. Take
\[
  g_i=1+\gamma_i Z^x+\eta_i Z^{b-1}+T_iZ^b,\qquad
  \gamma_i=\begin{cases}\gamma_C&i\in C\subseteq U,\\0&i\in I.\end{cases}
\]
The $\eta_i$ can be chosen so the scalar polynomials obtained by
putting $T_i=1$ are pairwise coprime. Each root of a previous one
is nonzero and excludes at most one choice of $\eta_i$. Their squares
are the operator squares, so the product divisibility argument of
Section~\ref{sec:long} applies.

\lead{A small array of coefficients}
Allow only exponents in the additive semigroup generated by $x,b-1,b$
including zero. Up to $2tb$ every such exponent has a unique
expression $hx+r(b-1)+jb$ with $h,r,j\ge0$. Indeed
$(2t+1)x=2tb+c$, so there are at most $2t$ summands. The deficit
$ch+r$ from $(h+r+j)b$ is less than $b$ and $r<c$, which recovers
all indices. For supported polynomials or series put
\[
 [P]=\sum_{0\le h,j\le t}([Z^{hx+jb}]P)X^hY^j
 \quad\text{in the coefficient space over }\K[X,Y]/(X^{t+1},Y^{t+1}).
\]
Here a coefficient outside the degree range is zero. To compute
an extracted coefficient of a product, each contributing pair of
exponents must sum to $hx+jb\le2tb$. By uniqueness their $b-1$
multiplicities are both zero and their other indices add separately
to $h,j$. Conversely each such split contributes. This is precisely
truncated multiplication, also for operators acting on vectors.
The support restriction is essential to this argument. A series
with constant coefficient one can be inverted without leaving the
support by the geometric series.

\lead{The dealer's constraint}
In the truncated ring put
\[
 U_\A=\prod_C(1+\gamma_C X+Y)^{a_C},\qquad
 U_\B=\prod_C(1+\gamma_C X+Y)^{b_C}.
\]
These are unchanged by replacing the residues by the actual counts,
since $(1+\gamma X+Y)^{m_t}=1$ there. Use the space of supported
polynomials of degree at most $D$ for which $[P]/U_\B$ is independent
of $X$. For $H$ in family $\mathcal H\in\{\A,\B\}$ we have
\[
  [Q_H]=U_{\mathcal H}K_H,\qquad
  Q_H=\prod_{i\in H}g_i,\qquad K_H=\prod_{i\in H\cap I}(1+T_iY).
\]
Here $K_H$ is an invertible operator depending only on $Y$.

For $B\in\B$, every zero-view polynomial is $Q_Bv$ by the degree
bound. Every such polynomial belongs to the space, and its endpoints
are $(v,T_Bv)$. The endpoint map on the whole space is onto, since
for any fixed $B\in\B$ the polynomial $Q_Bv+Z^D u$ has endpoints
$(v,T_Bv+u)$ for arbitrary $v,u$. The extraction of $Z^D u$ is zero by
$a+t>t$ and uniqueness when $D\le 2tb$, and by size otherwise.

For $A\in\A$ the kernel consists of the allowed multiples $Q_A L$
with $\deg L\le tb$. The quotient is supported by formal inversion.
Since $K_A$ is an invertible function of $Y$, the constraint says
$[L]=(U_\B/U_\A)F_0(Y)$ for some vector polynomial $F_0$. Writing
$\Phi_h=[X^h]\Phi$ and $e=\sum_C(b_C-a_C)$, factoring out $1+Y$
in each factor gives
\[
 \frac{U_\B}{U_\A}=\sum_{h=0}^t\Phi_h X^h(1+Y)^{e-h}.
\]
Negative powers use the truncated inverse. Since $tx+b>tb$,
all coefficients of $X^tY^j$ with $j>0$ in $[L]$ vanish. Therefore
$\Phi_t(1+Y)^{e-t}F_0(Y)$ is constant. By $\Phi_t\ne0$ and $v=L(0)$,
\[
 F_0(Y)=(1+Y)^{t-e}v,\qquad
 [L]=\sum_{h=0}^t\Phi_h X^h(1+Y)^{t-h}v .
\]
The coefficient at $X^0Y^t$ is $v$ since $\Phi_0=1$.
This is exactly $[Z^{tb}]L$, so the endpoints of $Q_A L$ are
$(v,T_Av)$. Conversely substitute $Z^x,Z^b$ for $X,Y$ in this last
expression for $[L]$. It gives an actual quotient of degree at most
$tb$ with the required extraction for every $v$. This proves both
assertions about the endpoint images. The smaller coalition may have additional kernel vectors
with both endpoints zero.
\end{proof}

\subsection{Multislices and coding across partitions}
In a projection term, apply Lemma~\ref{lem:gap} row by row in
Lemma~\ref{lem:pack}. The disjoint projections permit a single table
$f$ with the specified values. The same divisors can be used with
the construction of Section~\ref{sec:four}, translating only on $I$.
Write $R_0$ for the ratio on an ordinary layer, either $\rho_*$ or
four on its longer blocks. Take a common field and common blocks
throughout. For partial problems on fewer coordinates use zero
padding of addresses into the same table domain before applying $E$.
Choose $Q>n$ and, whenever the two-size divisors are used,
$Q>n(2t+2)^2$ for every gap in use, also $Q>q$ for packing. Terms
with an empty support disappear before a table is chosen.

\begin{theorem}[Multislices]\label{thm:multi}
For a fixed positive gap $t$ the maximum ratio can be taken to be
\[
 R_0\binom nt+\sum_{j=1}^t\binom{n-1}{j-1},
 \qquad\text{or}\qquad
 (2t+2)^2R_0\binom{R+t-1}t m_t^{2t}
\]
when a suitable partition into $R$ cells is available for the second
bound. For every fixed $w$, the ratio for a width-$w$ multislice is
$O_w(R_0 n^w)$, or $O_w(R_0 R^w)$ if every positive gap admits such
a partition. With the nearby-pair hypothesis of Corollary~\ref{cor:near}
the ratio for that pair is $O_t(R_0(D+1)^{2+t/2}\log^2(n+1))$.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:van} for the first bound. For the second apply
Lemmas~\ref{lem:project} and~\ref{lem:compose} with the just constructed
schemes, each of ratio $(2t+2)^2 R_0$. The size splits are those of
Theorem~\ref{thm:reduce}, with one field symbol per secret symbol in
threshold components. The array of partitions of Corollary~\ref{cor:near}
works unchanged, summing the second bound over its entries.
\end{proof}

The order $O_w(n^w R_0)$ also follows by inserting a cheap single
slice into the deletion recursion of Section~\ref{sec:bit}. At
margin zero use the prescribed layer on the restricted ground set.
At higher margins view the common block as a single extension-field
symbol for the outer threshold. This is linear over the base field,
and the cost grows by at most $n$ at each step. This argument gives
neither the partition estimate nor the typical constant below.
For the more general use of slice formulas in amortized sharing,
see~\cite[Theorem~3 and Section~5]{ABNPP22}.

\lead{Reconstruction and privacy across trials}
The next lemma specializes the incomplete decomposition method
of~\cite[Theorem~3 and Corollary~4]{DJM98} to vector blocks.
The reconstruction and leakage parameters are $(d,0)$ and $(2d,d)$.
Theorem~3 allows incomplete promises, while Corollary~4 gives the
corresponding cost rule for complete structures. See also
\cite[Theorem~2.1]{Sti94} and the partition construction
in~\cite[Construction~5.9]{ABNP20}.

\begin{lemma}[Coding across trials]\label{lem:trials2}
Let $d\ge1$. Suppose $u=2d$ trials keep one designated side throughout and
each opposite member in at least $d$ trials. If each retained problem
has a multilinear scheme of ratio at most $\beta$ on a common block,
over $\K$ of size greater than $u$, the whole problem admits ratio
at most $2\beta$ on $d$ blocks.
\end{lemma}
\begin{proof}
View a block as a vector of field symbols. Evaluate the following
polynomials coordinatewise at $u$ distinct points, sharing one
evaluation per trial with independent coins.
\begin{itemize}
\item If all losers are kept, put the $d$ data blocks in the
coefficients of a polynomial of degree below $d$. Each winner can
interpolate from its retained trials and every loser has a private
view conditional on every evaluation vector.
More precisely, given all evaluations, the product of the trial view laws for that loser
is unchanged if every evaluation is replaced by zero. Thus this
product is independent of the data.
\item If all winners are kept, put the data in degrees $d$ through
$2d-1$ and independent uniform blocks in the lower $d$ coefficients.
A winner gets all $2d$ evaluations and interpolates the polynomial.
For a given loser, let $h\le d$ be the number of unprotected trials.
The first $h$ random coefficients have an invertible Vandermonde
matrix on these points. Thus the $h$ evaluations are jointly uniform
for every secret, even given the other low coefficients. Given them, sample the unprotected shares
by the corresponding dealers. All other trial views have laws
independent of the evaluations. Conditional on the complete evaluation
vector the coins are independent, so averaging leaves precisely this
joint simulation given only the $h$ evaluations.
\end{itemize}
The ratio is at most $2d\beta/d=2\beta$ in either case.
\end{proof}

\Needspace{12\baselineskip}
\begin{theorem}[Typical structures]\label{thm:constants}
For almost all access structures, on $d=O(\log(n+1))$ basic blocks
the maximum ratio is at most
\begin{equation}\label{eq:const}
                       17155 R_0+10 .
\end{equation}
In particular, at all lengths above $2^{n\log n+O_\eps(n)}$ bits
a ratio of $102940+\eps$ suffices for any fixed $\eps>0$.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:trials} with the two preceding results already gives
constant ratio for constant $R_0$. For the numerical bound use
Lemma~\ref{lem:eight}. In gap one expand $\sum_i d_i=1$ modulo two
for the eight cell differences. A single discarded cell of weight
one suffices for each of the $8\cdot2$ nonzero pairs of residues.
In gap two use the identity in $\bit$
\[
 \sum_{i<j}\binom{d_i+d_j}2
 =7\sum_i\binom{d_i}2+\sum_{i<j}d_i d_j
 =\binom{\sum_i d_i}2=1.
\]
Merge each chosen pair into one discarded cell $C$ with $h_C=2$
and $\gamma_C=1$.
Eight ordered pairs of counts modulo four have difference $2$ or $3$
modulo four. Hence there are at most $28\cdot8$ terms. In both
expansions more cells change than we discard, and the coefficient
in~\eqref{eq:phi} is one.

Split winners by the three sizes and the class above them, and
losers by the three sizes and the class below. Before empty
classes are removed, the sixteen pairs comprise two gap-one
pairs, one gap-two pair, three equal pairs and ten threshold pairs.
Code only the positive gaps and repeat other components $d$ times.
Using $b=16,36$ for the positive gaps gives
\[
 2(2\cdot16\cdot16+28\cdot8\cdot36)R_0+3R_0+10=17155R_0+10.
\]
Take $u=2d$ common to both gaps and $Q>\max\{36n,u,q\}$,
omitting $q$ for the construction of Section~\ref{sec:four}.
Every component then handles the same vector of $d$ blocks. The choice $R_0=10$ gives $171560$,
and $R_0=4$ gives $68630$ on the much longer blocks.
For the all-length assertion use Theorem~\ref{thm:single} with
$R_0\le6+\eps/(2\cdot17155)$ on the basic block. This gives at
most $102940+\eps/2$ before repetition. For
$L\ge 2(102940+\eps/2)d\Lstar/\eps$ the padding factor
$1+d\Lstar/L$ gives the asserted bound. This proves Theorem~\ref{thm:main}(ii).
\end{proof}

For comparison every nonconstant structure has $\rho\ge1$. Choose
a losing set $B$ made winning by adding $i$. For a uniform secret,
$L=I(s;X_i\mid X_B)\le H(X_i)\le b_i$ by privacy and reconstruction.
In fact almost all structures require $\rho\ge3/2$, as noted
in~\cite[Section~1.1]{BF} and~\cite[Section~3]{Note120}.
By Mart\'i-Farr\'e and Padr\'o~\cite[Theorem~4]{MP07}, information
rate greater than $2/3$ forces a matroid port. For $\rho<3/2$ a
uniform secret gives such a rate. By Farr\`as~\cite[Proposition~5.1]{Far20}
the logarithm of the number of ports is $\Theta(2^n/n^{3/2})$,
whereas independent middle-layer choices already give logarithm at
least $\binom n{\floor{n/2}}$ for large $n$. Thus the order in
\eqref{eq:const} is optimal, with a large gap in the constant.

\Needspace{18\baselineskip}
\section{Secret-length tradeoffs and lower bounds}\label{sec:trade}

\subsection{Grouping the address bits}
To reduce the number of seeds in Lemma~\ref{lem:pack}, put $b$ address
bits in one field coordinate. Here $b$ denotes the group size and is
unrelated to remainder degrees. Set $r=\ceil{n/b}$, $s=2^b$, and
choose an additive subspace $A\subseteq\K$ of size $s$.
Use a binary basis of $A$ in each coordinate, padding the last group
with zeros. This gives the linear injection $E$ into $A^r$. As before,
zero out the discarded bits first. Extend the resulting table to
all of $A^r$.

For grid vanishing with multiplicities see Ball and
Serra~\cite[Theorem~3.1]{BS09}. We need the following degree
bound for simultaneous interpolation.

\begin{lemma}[Interpolation on a grid]\label{lem:grid}
For every integer $p\ge1$, there is an $F$ satisfying~\eqref{eq:line}
with $B_{z,v}=1$ on the grid and degree at most
$m=r(s-1)+s(p-1)$.
\end{lemma}
\begin{proof}
Let $\mathfrak m_z=(Z_1-z_1,\ldots,Z_r-z_r)$ be the point ideal.
For distinct points the ideals are comaximal, and so are their $p$th
powers. Indeed if $u+v=1$ with one summand from each ideal,
each term of $(u+v)^{2p-1}$ contains $u^p$ or $v^p$.
The Chinese remainder theorem gives a polynomial with residues $f(z)$
modulo $\mathfrak m_z^p$ simultaneously. Put
$g_i(Z_i)=\prod_{\alpha\in A}(Z_i-\alpha)$. Repeated monic division
in the variables gives a sum of scalar multiples of
$Z^\alpha\prod_i g_i^{\nu_i}$ with $0\le\alpha_i<s$. Delete every
term with $\sum_i\nu_i\ge p$. Such terms lie in all the required ideal
powers. The remaining degree is at most $m$, and substitution of a
line through $z$ sends $\mathfrak m_z^p$ into $(T^p)$.
\end{proof}

Take $p=r$. We obtain
\begin{equation}\label{eq:trade}
 q=2rs-s,\qquad \rho_*=4s-2s/r,\qquad \Lstar=rQ^r\log Q .
\end{equation}
For example, for each fixed $b$, $Q=\Theta_b(n)$ suffices for the
typical construction, giving constant ratio with
$\log(d\Lstar)=(n/b)\log n+O_b(n)$. Increasing $b$ lowers the
coefficient of $n\log n$ at the expense of the constant in the ratio.

\begin{theorem}[Singly exponential lengths]\label{thm:trade}
Fix $C>1$. For all sufficiently large $n$, every single slice and
almost every access structure have binary multilinear schemes for all
integer lengths $L\ge L_0$, with
\[
 L_0\le 2^{Cn},\qquad
 \rho=O_C\left((n/\log n)^{1/(C-1)}\right).
\]
The same assertion holds with an extra factor $O_w(n^w)$ for every
width-$w$ multislice of fixed width, or $O_w(R^w)$ under the
partition hypothesis of Theorem~\ref{thm:multi}.
\end{theorem}
\begin{proof}
Choose
\[
 b=\ceil{\frac{\log n-\log\log n}{C-1}+K_C},
 \qquad (C-1)K_C>\log(C-1)+4,
\]
with $K_C$ fixed and positive. Use the smallest power of two $Q$
exceeding $q$, the required field size for the divisors and the
number of outer evaluations. As $rs/n\to\infty$, $q$ dominates the
other requirements for large $n$, and $\log Q\le b+\log r+2$.
Use $L_0=d\Lstar$ for the typical construction, and $d=1$ when
there is no outer code. Since $rb\le n+b$, we have
\[
 \log L_0\le n+\frac{n}{b}(\log r+2)+O_C(\log n).
\]
Here $\log r=\log n-\log\log n+\log(C-1)+o(1)$, so the right side
is at most $Cn-\Omega_C(n/\log n)$. Indeed
$(C-1)b-(\log r+2)\ge (C-1)K_C-\log(C-1)-2-o(1)>2$
eventually. The resulting saving absorbs the ceiling losses and
$\log(dr\log Q)=O_C(\log n)$. The ratio follows from
$s=O_C((n/\log n)^{1/(C-1)})$, \eqref{eq:trade} and
Theorems~\ref{thm:multi} and~\ref{thm:constants}. Independent
repetition and padding cost a factor at most two. This proves
Theorem~\ref{thm:main}(iii).
\end{proof}

For example, $C=2$ gives ratio $O(n/\log n)$ and $C=3$ gives
$O(\sqrt{n/\log n})$ on typical structures. For comparison,
part (b) of Note 120~\cite[Theorems~6.1, 7.1 and~8.2]{Note120} with $C=1+\eta$,
$0<\eta\le1$, gives a per-server bound $4n(2n)^{2/\eta}$ and hence
an $O_\eta(n^{4+2/\eta})$ bound via its width-two reduction.
The note allows the output alphabet to be any finite field.
In particular at $C=2$ this comparison gives $O(n^6)$ over $\bit$.
Both approaches use interpolation along lines in the shorter regime
and permutations of function labels in the longest regime. The
packed coefficients in~\eqref{eq:line} and the multiplication of
operators in the remainder constraint are what yield our binary
bounds.

\lead{A further comparison at the same length}
One can improve the comparison bound by changing the parameters
in the proof of Note 120. We give the deduction since the note
states part (b) only for $\eta\le1$. Put $\eta=C-1>0$, $m=n-1$ and
\[
 h=\ceil{(\log m-\log\log m)/\eta+A_\eta},\qquad
 b=\ceil{m/h},\qquad q=2^{h+\ceil{\log(b+1)}} ,
\]
where $A_\eta>0$ and $\eta A_\eta>\log\eta+4$.
In~\cite[Proposition~7.5 and Corollary~7.4]{Note120} the program
has width $2q^b$. For $D=b(2^h-1)$ the first server handles
$D+1$ instructions, including the two endpoints of half cost, and
each other server handles $D$. Hence the block has $\ell=q^b$
output symbols and $c\le2D$. Since
$\log b=\log m-\log\log m+\log\eta+o(1)$, we have
\[
 m\le\log\ell\le m+h+(m/h+1)(\log b+2)\le (1+\eta)m
\]
eventually, by the same slack calculation. The output field may
be binary and $\ell$ easily satisfies $2^\ell>n$. Put
$X=(n/\log n)^{1/(C-1)}$. Theorem~6.1 of the note now gives
$O_{C,w}(n^{w+1}(n/\log n)X)$ for fixed width, including zero,
and $O_C(n^3(n/\log n)X)$ for typical structures. Repetition and
padding extend this comparison to all integer $L\ge 2^{Cn}$.
The quotient $n^4/\log n$ compares the two typical upper-bound
expressions. It gives no lower bound on the note's method.

For a different tradeoff on \emph{all} structures, Zyskind
\cite[Theorem~1.1]{Zys26M} fixes the field and
$0.345326<\beta<1/2$. For $0\le\theta\le1$ a common secret
dimension $d$ with $\log d\le B\theta n+O(1)$ suffices for
$\log(M_{\rm tot}/L)\le(1/2-(1/2-\beta)\theta)n+O(\log(n+1))$,
where the constants may depend on the field and $\beta$.

\subsection{The field-independent obstruction}\label{sec:lower}

For scalar linear sharing Nir~\cite[Theorems~1.1, 1.8 and~7.1]{Nir26}
gives an upper bound of $2^{\ceil{n/2}-1}+1$ symbols per party over
each finite field and a typical lower bound of $2^{n/2-o(n)}$
span-program rows simultaneously over all fields. The restriction
to a scalar appears in~\cite[proof of Corollary~1.2]{Zys26M}
and~\cite[p.~4, footnote~2]{Note120}. To retain the explicit
polynomial factor in bits we use the count of Beimel and Farr\`as.

\begin{corollary}[Of Beimel and Farr\`as]\label{cor:lower}
For almost every access structure, simultaneously for all finite
fields and all multilinear schemes with ratio $\rho$ and bit length
$L$, one has
\[
                 L=\Omega\left(\frac{2^{n/2}}{\rho n^{5/4}}\right).
\]
\end{corollary}
\begin{proof}
First restrict the secret to $x e_1$ for \emph{every} $x\in\K$.
The resulting scalar scheme in the sense of~\cite[Definition~2.3]{BF}
has stacked shares $u x+Vr$ with the original uniform coins $r$.
For any coalition $H$ its view is uniform on
$u_H x+\operatorname{im}V_H$. Privacy is equivalent to
$u_H\in\operatorname{im}V_H$. Otherwise a linear functional killing
that image and taking $u_H$ to one recovers $x$. These alternatives
are unchanged on restricting further to $x\in\{0,1\}$, using
the very same matrix and share alphabets.

Theorem~3.11 of~\cite{BF} applies simultaneously over finite fields.
Its proof on pp.~19--20 uses total bit threshold
$D=0.4\cdot2^{n/2}n^{-1/4}$. To make explicit why the same count
covers our conventions, let $d\ge1$ be the total number of share
symbols and $q=|\K|$. Replace $V$ by a column basis, preserving
every projected image. Its rank is at most $d-1$, since the full
set reconstructs. Pad with zero columns to a $d$-column matrix
including $u$. Its $d$ row labels allow parties with no rows.
The image criterion determines the structure, so $n^d q^{d^2}$
descriptions suffice. With $d\log q\le D$,
summing over $q\le2^D$ and $1\le d\le D/\log q$ costs at most
\[
 2^D\floor D\,2^{D\log n+D^2}\le 2^{3D^2}
\]
for large $n$, taking one model per field. Since
$3D^2=0.48\cdot2^n/\sqrt n$ and
$\binom n{\floor{n/2}}\sim\sqrt{2/\pi}\,2^n/\sqrt n$,
this is a single negligible family. Outside it,
$D\le M_{\rm tot}\le n\rho L$, as required.
\end{proof}
This is a change of parameters in a known lower bound. In particular
a growing choice of the field does not permit $L=2^{o(n)}$ at constant
ratio in the multilinear model. The bound does leave room for
$L=2^{O(n)}$.

\lead{Dealers of bounded degree}
Note 119~\cite[Definitions~4.1--4.3 and Theorem~4.4]{Note119} gives a different restriction, on the
dealer as a function of its coins for each fixed secret, with
arbitrary reconstruction. The tape is uniform on a finite abelian
group and the output groups are finite abelian. For each fixed secret,
the dealer has functional degree at most $j$ in its tape if and only if
all $(j+1)$-fold additive differences in the tape vanish~\cite[Definition~2.1
and Lemma~2.2]{AM21}. Fix the error parameters in advance. In the note's notation let $\delta$ be the reconstruction
error and $\epsilon$ the privacy error in total variation, and put
$\gamma=1-2\delta-\epsilon>0$. For $n\ge13$, outside a fraction at
most $n2^{-\binom n{\floor{n/2}}/2}$ in the note's convention
(which permits the empty family), the note gives, simultaneously
for $1\le j\le n-2\log n-4$, the total bit bound
\[
 M_{\rm tot}\ \ge\
 \frac j4\left(\frac{2^n}{12\sqrt n}\right)^{1/(j+1)}
                 -2\log(1/\gamma)-8 .
\]
Excluding the empty family leaves the exceptional fraction $o(1)$.
This also applies by restriction to two secrets. For fixed $j$ and
fixed positive gap $\gamma$ it excludes polynomial total size.
Our one-bit proof uses general local maps and makes no bounded-degree
claim. At degree two the exponential order is attained by
\cite[Definition~3.3 and Theorem~8.3]{BOP21}, with maximum
$2^{n/3+o(n)}$ bits for a bit over $\bit$ on almost all structures.
Their polynomials have vanishing third differences, and the factor
$n$ from maximum to total leaves the exponent unchanged.
In the linear case the direct application of~\cite{BF}
suffices for Corollary~\ref{cor:lower}.

\subsection{What prevents shorter blocks in the interpolation construction}
The following restriction explains why changing the grid in
Section~\ref{sec:trade} alone may be insufficient. It concerns the
specific use of a whole middle-layer table in Lemma~\ref{lem:pack}.
For a distinct length obstruction for two-server multilinear
$\INDEX$-CDS see~\cite[Proposition~7.3]{BL}.

\Needspace{11\baselineskip}
\begin{proposition}\label{prop:limit}
Consider a middle layer with $N=\binom n{\floor{n/2}}$ entries and a
uniform truth table there. Use an injective binary linear address
map, all $Q^r$ seeds, $p$ symbols per seed and both arrays at all
$q=m+p<Q$ nodes, with a degree-at-most-$m$ polynomial satisfying
\eqref{eq:line}. Allow all parameters and the map to depend on the
table. For a $1-o(1)$ fraction of the tables, constant $\rho_*$ in
this construction requires $\log\Lstar=\Omega(n\log n)$.
For fixed $C>1$, $\Lstar\le2^{Cn}$ requires
$\rho_*=\Omega_C((n/\log n)^{1/(C-1)})$.
\end{proposition}
\begin{proof}
Condition~\eqref{eq:line} implies that the polynomial is nonzero
at each accepted point and in $\mathfrak m_z^p$ at every rejected
point. Indeed the coefficient of $T^j$ after substitution is the
degree-$j$ homogeneous part of the translated polynomial evaluated
at $v-z$. For $j<p<Q$ vanishing at every direction implies polynomial
vanishing by the individual degree bound.

First suppose that on $M$ points every singleton has a polynomial
of this kind. One can then prescribe arbitrary residues modulo the
$p$th powers of the $M$ point ideals by a polynomial of degree at
most $m+p-1$. At each point divide the desired residue by the
singleton polynomial, a local unit, represent the quotient in local
degree below $p$, multiply back by the singleton polynomial and sum.
By dimensions, and separately by linear independence of the singleton
polynomials,
\[
 M\binom{r+p-1}{r}\le\binom{r+m+p-1}{r},\quad
 M\le (1+m/p)^r,\quad M\le\binom{r+m}{r}.
\]
In the ratio of the two binomials on the first line, the factors
are $1+m/(p+i)$ for $0\le i<r$, proving the middle inequality.

To apply these estimates fix the field, parameters and map and
consider the family of all accepted sets on the layer. If all
traces on some $M=\ceil{N/4}$ entries occur we have the required
singletons there. Otherwise no $M$ entries are shattered.
By the trace bound of Sauer~\cite{Sauer} the family then has size
at most $\sum_{j<M}\binom Nj\le2^{h_2(1/4)N}$, since $M-1<N/4$.
Indeed splitting on one coordinate gives a union of traces of
shattering dimension at most $M-1$ and an intersection of dimension
at most $M-2$, yielding the sum by Pascal induction. For
$\log\Lstar\le n\log n$ the number of choices of parameters and maps
is at most $2^{O(n^2\log n)}$, since $m,p<Q$ and the images of $n$
basis vectors take $nr\log Q$ bits in a fixed model of the field.
Here $r\log Q\le n\log n$.
There is no charge for choosing the nodes in this count, since
the necessary vanishing and nonvanishing conditions ignore them.
Larger lengths already satisfy the first conclusion and eventually
exceed $2^{Cn}$. Thus outside a negligible set we may use the three
inequalities with $\log M=n-O(\log n)$.
In fact the exceptional count is at most $2^{h_2(1/4)N+O(n^2\log n)}$.

Now $r\le n\log n$. The last binomial bound implies
$Q=\Omega(n/\log n)$, since if $m<n$ then
$\log M\le m\log(r+m)$, and otherwise $Q>m\ge n$.
At constant $\rho_*=2(1+m/p)$ we need $r=\Omega(n)$, giving the
first conclusion. If $\log\Lstar\le Cn$, we have
$r=O_C(n/\log n)$. As $M^{1/r}\to\infty$, the estimate
$\binom{r+m}{r}\le(e(1+m/r))^r$ gives $Q\ge c r M^{1/r}$ for an
absolute $c>0$. Thus
\[
 Cn\ge\log M+r\log r-O(r).
\]
Put $x=(\log M)/r$. If $x\le 2\log n/(C-1)$ then
$r=\Omega_C(n/\log n)$, so dividing by $r$ gives
$(C-1)x\ge\log n-\log\log n-O_C(1)$. This bound also holds
when $x$ is larger. Since $\rho_*\ge2M^{1/r}$ the result follows.
\end{proof}

The same conclusion applies to the direct central-table component
of our typical construction. Indeed the locations of $O(N/n)$
defects among $O(N)$ positions take $o(N)$ bits to specify by the
binomial bound, more precisely $O(N\log n/n)$ bits. The central
table and orientation together with this list then determine
the structure. The exceptional tables counted above therefore account
for only $2^{h_2(1/4)N+o(N)}$ structures. This remains negligible relative to $2^N$, for either orientation.
An unspecified $o(1)$ fraction of exceptional tables would not
suffice for this argument. The conclusion concerns only the direct
component using the whole table and all seeds.

\section{Open problems}
In the terminology of~\cite[Section~3]{Note120},
Theorem~\ref{thm:main}(ii) determines the order of the typical
information ratio, leaving its optimal constant open. Part~(i)
gives polynomial ratio already for one bit with unrestricted dealers.

\lead{The shortest blocks at constant ratio}
Can one obtain constant ratio with $2^{O(n)}$ bits, even for a
single arbitrary slice? Grouping more bits reduces the number of
seed coordinates but increases the number of interpolation nodes
per packed coefficient. It would be useful to know whether one can
avoid this loss without taking the full set of field-valued seeds.
For almost all structures, can one obtain \emph{constant} ratio at
subexponential length with unrestricted dealers and reconstruction?

\lead{The one-bit exponent}
Beimel and Farr\`as~\cite[Theorem~3.12]{BF} give a typical
$\Omega(\log n)$ lower bound on maximum share size.
The distributed protocol below pays both for polarization of the
address and for converting small errors into perfect security.
Can one reduce either cost, or obtain a direct perfect construction
whose share length is nearly linear? It would also be useful to
reduce the large constants in the asymptotic bound.

\lead{Beyond typical structures}
Does every width-two multislice admit constant ratio? The proof for
almost all structures uses restrictions on nearby pairs to obtain
a constant number of terms per trial. A solution for arbitrary
layers would have to deal with coalitions with many close opposite
partners. Another problem is to identify larger families of increasing
width for which one-bit shares are polynomial.

\Needspace{10\baselineskip}
\renewcommand{\refname}{8\quad References}
\pdfbookmark[1]{8 References}{refs}
\begingroup
\small
\raggedright\interlinepenalty=10000
\let\paperbibliography\thebibliography
\renewcommand{\thebibliography}[1]{\paperbibliography{BFMP17}}
\newcommand{\etalchar}[1]{$^{#1}$}

\endgroup

\clearpage
\appendix
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}

\section{Perfect CDS for a distributed address}\label{sec:cds}

This appendix establishes the communication bound in
Theorem~\ref{thm:lookup} used in the one-bit reduction. Throughout,
$n$ is the address length $m$ of that theorem, $N=2^n$, $D\in\bit^N$,
$y\in\bit^n$ and $f=D_y$. Alice holds $D$ and the secret $s$.
The $k$ remaining senders hold an arbitrary partition of $y$.

\lead{Sources and scope}
The starting point is the polynomial-communication CDS of Bogner
and Verduyn Lunel~\cite{BV}. Their Section~3 uses the PIR answer
chain of Ragavan~\cite[Section~7.3, Lemmas~7.12--7.16 and
Theorem~7.17]{Rag26}. PIR servers in that chain have a different
role from holders of individual address coordinates. Theorems~1
and~2 of~\cite{BV} give a protocol with both errors at most $.01$
and a conversion for two $n$-bit inputs with costs $O(nc)$ and
$O(n(c+r))$ from communication $c$ and shared randomness $r$.

We follow the mask, tree and grouped-sampling approach of Bogner's
Prove2Me contribution~\cite{Bogner}. The campaign accounts,
including~\cite{Lasri17}, credit Dmitry Grinko for the shared-tree
and sampling ideas. The public statement in~\cite{Bogner} names
\texttt{CDS.Pulse.Roll.upper}. We use the campaign records for
attribution and for their two-input bounds. We give our formulation
of the row recovery, mask transformations and conditional estimates
below, without assuming any intermediate formal declaration.

The distributed approach was already circulating, including the
correction attributed in that circulation to Philip Verduyn Lunel.
For the application here we verify a 46-phase schedule and realize
the masks by messages local to individual bits. The proof must
account for the full auxiliary publication, correctness at an
address different from the one conditioned on, and private delivery
of a correction. Revealing the local equality tests could separate
the two parts of the correcting mixture.

\lead{Guide to the proof}
First we reduce lookup to a sequence of answers, each requiring
either a raw mask or a transformed mask for each step. Next we
construct a probability distribution on labeled trees. On accepting
inputs a path event signals one secret, and on rejecting inputs the
two distributions are close. To save communication, different trials
will obtain their path choices from short common seeds. We analyze
this dependence before realizing the distribution with local
messages. Finally we compress the trees and remove both errors
exactly. The intermediate probability distributions need not be
dyadic. Only the last protocol uses the finite shared tape.

\subsection{Retrieving a polynomial with errors in whole rows}\label{sec:rows}
We start with the row recovery argument for the degree reduction. We will need the precise dependence of each
visible row on its own address coordinate and the width at each step.
Put $\ell=64\ceil{\log(n+2)}$ and $\K=\F_{2^\ell}$. All evaluation
points $\alpha_j$ in a row system are distinct. This is possible since we use at most $n$ rows at once and $2^\ell\ge(n+2)^{64}$. A clean row $Z_j$
consists of evaluations at $\alpha_j$ of $g$ binary-coefficient
polynomials of degree below $u$. We see $X_j=Z_j+E_j$, where at most
$r$ error rows are nonzero. Each can be corrupted arbitrarily. Throughout, separate affinity means affinity in each whole row over $\bit$, holding the others fixed.

\begin{lemma}[Separate affinity]\label{lem:rows}
Given at least $2r+(\ell+g+1)u$ rows at distinct points, every $\K$-valued function of
the $gu$ coefficient bits has a recovery formula valid for every such
error pattern. It is a $\K$-linear combination of products, using
at most one observation $X_{j,a}^{2^p}$ per row, $0\le p<\ell$.
For a repeated row of binary entries, a product of $h$ specified
bits can be recovered from $2r+h+1$ rows by a separately affine
formula over $\bit$.
\end{lemma}
\begin{proof}
For no errors, expand the function into products of at most $gu$
bits. Interpolate the first coefficient from $u$ rows. In each
summand remove only the row actually used and continue. Thus $(g+1)u$
clean rows suffice. A repeated row needs just $h$ clean rows for an
arbitrary function of the $h$ specified bits.

Assume a formula is correct through $b-1$ errors, $1\le b\le r$.
For a fixed $b$-set $D'$ of rows consider its discrepancy on errors
confined to $D'$. Setting any one of these errors to zero gives
zero discrepancy. Taking the full mixed difference in the $b$ rows
therefore leaves the discrepancy unchanged and expands it into terms
\[
             G(Z)\prod_{i\in D'}L_i(E_i)
\]
with each $L_i$ a permitted observation. For each $i$ write
$L_i=R_i^2$ by cycling the Frobenius powers. Group indices using
the same power $2^p$ in $R_i$. To a group $I$ of size $b'$ assign
$2b'+u$ positions $U$ including $I$ and no other designated position.
Use disjoint sets for all groups, leaving at least $(g+1)u$ reserve
positions. Indeed the groups use at most $2b+\ell u$ positions.

Let $\lambda_i$ be the Lagrange basis polynomials on $I$ and
$\omega_j=(\prod_{k\in U\sm\{j\}}(\alpha_j-\alpha_k))^{-1}$.
Use the determinant of the $I$ by $I$ matrix
\[
 M_{ih}=\sum_{j\in U}
  \left(\lambda_i(\alpha_j)\lambda_h(\alpha_j)
                    \omega_j/\omega_h\right)^{2^p} R_i(X_j).
\]
Its clean contribution before the Frobenius power vanishes by
Lagrange interpolation. The weighted sum extracts degree $|U|-1$
from a polynomial of degree at most $2(b'-1)+u-1<|U|-1$.
Each position contributes an outer product since the factor
$(\lambda_h(\alpha_j)/\omega_h)^{2^p}$ depends only on the column
for a fixed position. Hence at least $b'$ errors in $U$ are needed
for a nonzero determinant. By the Cauchy--Binet expansion in those
outer products, each monomial uses distinct positions, and a
designated position $i\in I$ can contribute only $R_i(X_i)$.

Multiply all the determinants to form $P$. On at most $b$ errors,
$P\ne0$ implies the reserve is clean. On errors confined to $D'$ the
matrices are diagonal with entries $R_i(E_i)$, so
$P=\prod_{i\in D'}R_i(E_i)$. Multiply $P$ by a formula for
\[
             G(Z)\prod_{i\in D'}(R_i(X_i)+R_i(Z_i)).
\]
Expand this last expression and recover each entire clean coefficient
using only the reserve. In particular, after selecting any subset
of the factors $R_i(X_i)$, treat $G(Z)$ times the remaining clean
factors as \emph{one} function and use the clean formula once.
Multiplying several formulas on the reserve could reuse a row.
Overlap with a determinant can only square
the same designated observation, again an allowed power. If $P=0$
this correction vanishes, as does the desired term on $D'$ in that
case. Otherwise the reserve is clean and a different error support
misses at least one designated position. On $D'$ the correction is
exactly the desired product of squares times $G(Z)$. Adding the
corrections for all $D'$ and terms proves the induction.

For repetition restrict to the chosen bits and use an auxiliary
binary extension with at least as many elements as rows. There is
just one power group since the entries, including corruptions, are
bits. Take $u=1$, so $2b+1$ positions suffice for it. The reserve uses
$h$ rows and binary entries square to themselves. One may apply a
binary linear functional on the field taking $1$ to $1$ to the final
answer. This preserves separate affinity over the bits.
\end{proof}

\begin{lemma}[Short rows]\label{lem:short}
For a degree cap $d\ge\ell^3$ there are binary linear maps $C_j$
from $n$ bits to $\ell\ceil{n/t}$ bits, $t=\floor{d/\ell^3}$, with
the following property. Any product of $h\le d$ chosen bits of $a$
can be recovered by a separately binary affine function on any set
of at least $2r+h+8d/\ell$ rows $C_ja$ with at most $r$ errors.
\end{lemma}
\begin{proof}
Divide $a$ into padded strings of length $t$, giving binary
polynomials $P_i$ of degree below $t$. The row is the list of
$P_i(\alpha_j)$ in a binary basis. Consider $h$ labeled factors,
including possible repetitions, at positions $r_j$ of polynomials
$P_{i_j}$. Distribute them among $g=\ell^2$ channels with at most
$w=\floor{h/g}+1$ per channel. Sort within each by $r_j$, giving
successive shifts $s_j=0,1,\ldots$.

For each subset of the labels add the selected $Z^{s_j}P_{i_j}(Z)$
within each channel. These $g$ polynomials have length at most
$u=t+w$. Their evaluations are binary linear images of the given
row, so errors remain in their original positions. Recover the
product of the channel coefficients at the $h$ specified shifted
positions $r_j+s_j$, using all the positions even for a proper
subset of labels. Lemma~\ref{lem:rows} applies since
\[
 (\ell+g+1)u\le(\ell+\ell^2+1)(2d/\ell^3+h/\ell^2)\le h+8d/\ell .
\]
Sum over subsets. Every expansion omitting a label occurs an even
number of times, leaving only permutations $\pi$ within channels.
The selected indices are now $r'_j=r_j+s_j-s_{\pi(j)}$ in
$P_{i_{\pi(j)}}$. Out-of-range terms vanish. For nonidentity $\pi$,
\[
 \sum_j((r'_j)^2-r_j^2)=2\sum_j r_j(s_j-s_{\pi(j)})
                         +\sum_j(s_j-s_{\pi(j)})^2>0 .
\]
The first sum is nonnegative by rearrangement and the shifts in each
channel are distinct. Descending induction on $\sum_j r_j^2$ from
$h(t-1)^2$ thus recovers the identity term. Apply a binary linear
functional taking $1$ to $1$ if necessary.
The subset sums, the inductive corrections and composition with the binary linear maps
are all separately affine on the original rows. A corruption in
one row never creates errors in another.
\end{proof}

\subsection{A sequence of local answers}
A raw mask is $U=(a,(b_j)_{j\in[n]})$, where $a$ is binary of
length $n$ and the $b_j$ have the row width. Its visible form is
\begin{equation}\label{eq:visible}
 v=a+y,\qquad V_y(U)=(v,(b_j+v_j C_ja)_j).
\end{equation}
The transform is a bijection for fixed $y$. For $d<\ell^3$ use
$C_j=\id$ and put $e=\floor{d/2}$. For larger $d$ use
Lemma~\ref{lem:short} and $e=\floor{d/2+4d/\ell}$.

\begin{lemma}[One step]\label{lem:step}
Fix a public degree cap $d$. For any Boolean polynomial in $y$ of
degree at most $d$, one can compute an answer from the polynomial
and the visible form alone. After adding it, the degree in $y$
is at most $e$ for every fixed raw mask.
\end{lemma}
\begin{proof}
Expand at $y=v+a$ into terms $a_I v_S$, where subscripts mean products
over sets and $h=|I|$, $s'=|S|$, $h+s'\le d$. No answer is needed
if $s'\le e$. For $h=0$ the term is visible. Otherwise take
$r=s'-e-1$. In the two cases $s'-2r=2e+2-s'$ is at least $h+1$
or at least $h+8d/\ell$, respectively. Use recovery of $a_I$ on
the rows in $S$.

Homogenize its separately affine formula by adding a leading
coordinate to every row, using this coordinate wherever the row
was absent in a monomial. Evaluate the resulting multilinear form
on the visible vectors
\[
                v_j(1,C_ja)+(0,b_j),\qquad j\in S .
\]
The term with no offsets is $v_S a_I$. A term using a nonempty
set of at most $r$ offsets is zero. After factoring out the remaining
$v_j$ it is the mixed difference of recovery on those offsets,
a sum of an even number of identical correct answers. All other
terms have at most $s'-(r+1)=e$ factors from $v$. This proves the
claim by summing these visible answers.
\end{proof}

Start with the unique multilinear representation of $D_y$ obtained,
for instance, by summing point indicators. Apply Lemma~\ref{lem:step}
to the residual polynomial, determined at each step by $D$ and the
earlier raw masks. Start the cap at $n$ and update it from $d$ to
$e$ regardless of cancellations. For $h_0=\ceil{\log(n+1)}+1$, the degree cap
after $h_0$ steps is at most
$n2^{-h_0}\exp(8h_0/\ell)<1$, since $n2^{-h_0}<1/2$ and $h_0/\ell\le2/64$. For any $H\ge h_0$, padding with
zero answers gives a bit identity
\begin{equation}\label{eq:tele}
 f+\sum_{i=0}^H A_i(D,U_{<i},V_{i,y}(U_i))=J(D,U_0,\ldots,U_H)
\end{equation}
for every mask sequence. The right side is the final constant
residual. The row width $w_i$ at step $i$ is $O(2^i\ell^4)$.
Indeed the deterministic cap $d$ before this step is at least
$\floor{n/2^i}$ by induction. Thus $n<2^i(d+1)$, and we use
$t\ge d/(2\ell^3)$ in the packed case and $d+1\le\ell^3$ for
repetition. For padded answers one can set $w_i=0$.

\subsection{A distribution with a detectable path}\label{sec:tree}
A word consists of a leading bit $e$ and a rooted tree. At level
$i<H$ each node holds a symbol in a binary vector space of size $M_i$
and has a child for every nonzero symbol. The leaves at depth $H$
are bits. The reference law is uniform on all fields. A \emph{hit}
requires $e=0$, a nonzero symbol at every node on the path obtained
by following the indicated child, and a terminal one. Put
$Q_i=1-1/M_i$ and $\pi=\prod_{i<H}Q_i$.

\ruletitle{One ideal trial for $(f,s)$}
Admit with probability $\gamma=2^{-129}$. On rejection force $e=1$
and take a uniform tree. On admission take $e$ fair. Only when $s=1$,
with probability $u$ replace the ordinary tree below by a uniform one.

An ordinary tree starts in state $h=f+e$ at the root. At depth $i$,
stop and force the current symbol to zero with probability $1-q_i$.
Otherwise choose a uniform nonzero label $k$, emit a uniform element
of $\{0,k\}$, continue in child $k$, and flip $h$ precisely on emission
of zero. At a reached leaf force a zero if $h=1$, and take a fair bit
if $h=0$. All unspecified fields are independent uniform elements.
\ruleend

If $f=1$, an ordinary word cannot hit, since a path of all nonzero
symbols starting at $e=0$ reaches the leaf in state one. With $s=1$
the hit probability is $\gamma u\pi/4$ from replacement.
To quantify the cost at $f=0$, let $g_{i,h}$ be the density of the
ordinary subtree relative to uniform given its initial state.
The leaf densities are $1$ and $2\1_{\{\mathrm{bit}=0\}}$.
Writing $w_k$ for a child subtree, $a_i=M_i(1-q_i)$ and
$c_i=q_i/(2Q_i)$, averaging the hidden choices gives
\begin{equation}\label{eq:dens}
 g_{i,h}=
 \begin{cases}
 a_i+c_i\sum_{k\ne0}g_{i+1,1-h}(w_k)&\text{at symbol }0,\\
 c_i g_{i+1,h}(w_k)&\text{at symbol }k\ne0.
 \end{cases}
\end{equation}
For $I_i=\E(1/g_{i,0})$ and $W_i=\max_h\Var(g_{i,h})$ under the
reference law, $I_H=W_H=1$. We have
\begin{equation}\label{eq:mom}
 I_i\le\frac{1}{M_i a_i}+\frac{2Q_i^2}{q_i}I_{i+1},\qquad
 W_i\le(M_i-1)(1-c_i)^2+\frac{q_i^2}{2Q_i}W_{i+1}.
\end{equation}
Indeed the zero branch has floor $a_i$ and on the other branches
the reciprocal is scaled by $1/c_i$. The conditional means are
$M_i-(M_i-1)c_i$ and $c_i$. The variances within a branch add
over the independent children.

Write $\chi^2(P\Vert Q)=\int(P-Q)^2/Q$ for densities with respect
to a common reference measure and $\TV(P,Q)=\frac12\int|P-Q|$.
At $f=0$, for the word laws $P_s$ the contribution of $e=0$ to
$\chi^2(P_1\Vert P_0)$ is $\gamma u^2(I_0-1)/2$, since the integral
of $(1-g)^2/g$ is $\E(1/g)-1$. At $e=1$ rejection alone gives a
floor $1-\gamma$ in the joint mass density with respect to counting
measure on $e$ and uniform tree measure. This contribution is at
most $\gamma^2 u^2 W_0/(4(1-\gamma))$.

If $1+I_0+W_0=O(A)$ with $A\ge1$, take
\[
 u=c\pi/A,\qquad T=\ceil{C/(u\pi)} .
\]
For $T$ independent trials output one exactly when any trial hits.
The miss probability is at most $\exp(-C\gamma/4)$. On rejection
inputs $f=0$ the product divergence is at most $\exp(O(Tu^2 A))-1$
by multiplying second moments of the likelihood ratios. Since
$Tu^2A\le Cc+c^2$ and $\TV\le\sqrt{\chi^2}/2$, take $C$ sufficiently
large and then $c>0$ sufficiently small to put both error and variation
below $10^{-5}$.

\subsection{A schedule and its numerical certificate}\label{sec:schedule}
For two $n$-bit inputs the four cited Prove2Me statements bound
\emph{communication} by $O_\eps(n^{r+\eps})$ for every fixed
$\eps>0$. Bogner~\cite{Bogner} used four phases with $r=3.288$.
{\O}stergaard tightened the estimates including rounding
($3.287948482$)~\cite{OstTight} and then revised the phase
boundaries, alphabet mixtures and fourth continuation cost
($3.28791035$)~\cite{OstSchedule}. We follow the 17-phase approach
of Lasri~\cite{Lasri17} ($3.2840025481$) in controlling the inverse
moment at each prefix and choosing the cutoff in
Section~\ref{sec:ticket} according to the first observed zero.
We verify the cutoff inequality and the trial count for the 46
phases of Table~\ref{tab:sched}. Both communication and shared
fair bits will be counted for this schedule.

We choose the $M_i,q_i$ to control the independent trial count and
the cost of sharing seeds between trials. Put
\[
 s_i=\log M_i-1,\quad b_i=-\log Q_i,\quad x_i=-\log q_i,
 \qquad S_j=\sum_{i<j}s_i,\quad B_j=\sum_{i<j}b_i,\quad X_j=\sum_{i<j}x_i .
\]
Let $P=10^{14}$, $W=P$, and take $H$ to be the least multiple of
$P^2$ at least $h_0$. In particular $H=\log n+O(1)$. The large
additive constant here is one reason the result is asymptotic.

Table~\ref{tab:sched} defines continuous piecewise linear functions
$S,B,X$ starting at zero on $[0,1]$. For a row $(a,v,c)$ use
a phase of length $v/P$ with slopes $S'=a/P$, $X'=c/P$.
If $a/P=j+\theta$ with $j$ integral and $0\le\theta<1$, take
\[
 B'=(1-\theta)b(j)+\theta b(j+1),\qquad
 b(j)=-\log(1-2^{-j-1}).
\]
Use $x_i=X'$ within the phase. In each block of $W$ levels use
$s_i=j,j+1$ in these proportions, ordered with $j$ first. Every
phase has $vH/P^2$ whole blocks and $\theta W=a-jP$ is an integer.
Thus each completed block realizes all three integrals exactly. Discrete prefix sums differ
from $H$ times the functions at the normalized argument by $O(W)=O(1)$.
We have $2\le M_i\le2^{18}$ and $0.2<x_i<0.9$.

Define $F=S-B$ extended constantly after $1$, $Z=S-2X$ and $R=X-B$
and use the same combinations of the discrete sums. We need
\begin{align}
 F(X(t)+r)&\ge Z(t)+R(r)+\xi t
             &&(0\le t,r\le1),\quad \xi=10^{-10},\label{eq:cert}\\
 \Delta&=\max_{0\le t\le1}\big\{X(t)+2(B(1)-B(t))+t-1\big\}.
                                                        \label{eq:delta}
\end{align}

\begin{lemma}[Arithmetic certificate]\label{lem:cert}
The table satisfies~\eqref{eq:cert}, $F$ is increasing up to one,
and
\[
 \Delta=X(1)=\frac{\sum_{(a,v,c)}v c}{P^2}
 =\frac{2839379820989046966986232881}{10^{28}},
\]
where the sum runs over the rows of Table~\ref{tab:sched}.
\end{lemma}
\begin{proof}
Here are exact rational instructions for checking the computation.
For $z\ge2$ an interval for $-\ln(1-1/z)$ is
\[
 L(z)=\sum_{k=1}^{120}\frac1{kz^k},\qquad
 U(z)=L(z)+\frac1{121z^{120}(z-1)} .
\]
The tail is bounded by a geometric sum. With $G=10^{21}$ let
$b^-(j)=\floor{G L(2^{j+1})/U(2)}/G$ and
$b^+(j)=\ceil{G U(2^{j+1})/L(2)}/G$. Form $B^-,B^+$ by linear
interpolation of the slopes as above. The slopes of $F^-=S-B^+$
are decreasing and positive, the last exceeding $0.0181$.
In particular every slope of $F$ on $[0,1]$ is positive.
Extend $F^-$ constantly. It is concave, so on each product of
two phase intervals
\[
 F^-(X(t)+r)-Z(t)-X(r)+B^-(r)-\xi t
\]
is concave. It suffices to check the corners. The maximum in
\eqref{eq:delta} also occurs at a breakpoint. The following loop
uses $t_i,\widehat S_i,\widehat X_i,B_i^\pm$ for the cumulative
values from the table at breakpoint $i$, starting at index zero.
\begin{quote}\small
Start each list at zero. For each row append its previous value
plus $v/P$ times the appropriate slope $1,a/P,c/P,(B^\pm)'$.
For all $0\le i,j\le46$ set $z=\widehat X_i+t_j$, $k=\max\{l:t_l\le z\}$,
and $y=\widehat S_k-B_k^+$. If $k<46$, add
$(z-t_k)(\widehat S_{k+1}-\widehat S_k-B_{k+1}^++B_k^+)/(t_{k+1}-t_k)$ to $y$.
Record $y-\widehat S_i+2\widehat X_i-\widehat X_j+B_j^--t_i/10^{10}$.
For each sign record the maximum over $i$ of
$\widehat X_i+2(B_{46}^\pm-B_i^\pm)+t_i-1$.
\end{quote}
The phase lengths sum to one. Of the $2209$ gaps the origin gives
zero, and the minimum elsewhere, at $(46,29)$, lies between
$1.94\cdot10^{-13}$ and $1.96\cdot10^{-13}$. For $i<46$ the largest
value with the upper slopes occurs at $i=44$ and is less than
$\widehat X_{46}-10^{-11}$. Since $B_{46}^+-B_i^+$ bounds the
suffix integral from above and the suffix vanishes at $i=46$,
the maximum is exactly $\widehat X_{46}$. Summing the integer
products $v c$ gives the stated numerator.
\end{proof}

\begin{table}[p]
\centering
\caption{The 46 phases, in order. The three data columns are integers.
Divide each by $10^{14}$ to obtain the slope of $S$, the phase length
and the slope of $X$, respectively.}\label{tab:sched}
\small\renewcommand{\arraystretch}{1.00}
\begin{tabular}{@{}rrrr@{}}
\toprule
Phase & $a$ & $v$ & $c$\\\midrule
1&1700000000000000&653623131535&89473710132420\\
2&1300000000000000&46584854733&68421072455460\\
3&1262500000000000&55575410246&66447387673245\\
4&875000000000000&92059478099&58531917423731\\
5&860680427635000&82031833011&58850431002486\\
6&637058442988000&169790446557&59339273078083\\
7&631590828924000&123140995670&59556846998617\\
8&506600000000000&156300023590&60588158171745\\
9&506200000000000&235376376641&60729893444474\\
10&505084139200000&90924643854&60806742446730\\
11&438000000000000&541668080770&62199441740471\\
12&437522647900000&234183319077&62210460751666\\
13&400000000000000&1230014245749&63076619038766\\
14&300000000000000&2027703092965&50384633692451\\
15&200000000000000&534848481012&33589755796746\\
16&181162500000000&94357299574&30426020673143\\
17&164425308642000&6044662918647&33509063522905\\
18&163475000000000&6828672395&33661519237974\\
19&144395000000000&13023622969&37925279617035\\
20&144138095238000&24406253750&37857803700745\\
21&143925000000000&261055992745&37801834335566\\
22&143591358025000&1014823125920&37714203425963\\
23&143175000000000&3925691345&37604847184315\\
24&143025000000000&351451826&37565449753980\\
25&142150000000000&105695643672&37452734221837\\
26&137714285714000&178446881919&38499006417749\\
27&134319179200000&202274145&37549880285536\\
28&133571330590000&41895196165&37340813895757\\
29&132381679200000&21321069411&37008238402552\\
30&125793650794000&54571712700&37299904275050\\
31&125300000000000&599051418834&37153528625383\\
32&120600000000000&44136066703&35759900656397\\
33&100000000000000&17322491337854&29651658919979\\
34&97300000000000&1518550245872&28851064129284\\
35&68300000000000&1044001328103&20252083044038\\
36&67900000000000&43695007096&20544231342173\\
37&67140000000000&50662292524&21466640147080\\
38&67115000000000&115352744993&21480483533534\\
39&67088149912000&5929310173609&21511896122779\\
40&67060000000000&19852295373&21544829408590\\
41&67000000000000&274067688636&21611502622324\\
42&66800000000000&1026217683772&21849950591365\\
43&66700000000000&4036224749&21966002409370\\
44&66475000000000&284383444015&22229235534460\\
45&65600000000000&37910645689&23252473554461\\
46&64235242651000&57546889181486&24849583948269\\
\bottomrule
\end{tabular}
\end{table}

On this finite menu $a_i$ is uniformly positive, since $q_i<2^{-0.2}$.
Also $q_i^2/(2Q_i)\le 2^{-0.4}$ since $Q_i\ge1/2$.
The first $j$ multipliers in the reciprocal recurrence~\eqref{eq:mom}
have product $2^{j+X_j-2B_j}$, and all additive terms are bounded.
Thus $W_0=O(1)$ and $I_0=O(A)$ with
\begin{equation}\label{eq:trials}
 A=(H+1)2^{\max_{0\le j\le H}(j+X_j-2B_j)},\qquad
 \log T=(1+\Delta)H+\log(H+1)+O(1).
\end{equation}
Indeed $\pi=2^{-B_H}$ and $\log T=2B_H+\log A+O(1)$, so the
second equality follows by the prefix approximation and the
availability of each phase endpoint.

\subsection{Implementing the path choices with fixed-length strings}
A \emph{ticket} at level $i$ is a string of 128 bits. Assign equal
numbers of tickets to all nonzero labels, maximizing this number
subject to reserving at least one ticket for a stop. With a uniform
ticket write $d_i$ for the pass probability. Then
$2^{-128}\le1-d_i\le 2^{18-128}$, since the unused count is
between one and $M_i-1$. Thus $d_i>q_i$ and
$\zeta=\max_i(-\log d_i)\le 2/(2^{110}-1)<\xi$ by
$-\ln(1-x)\le x/(1-x)$ and $\ln 2>1/2$. We use one ticket at each level,
including levels after a stop. To give the desired path probabilities
on admission we use the following weighting.

Process blocks of $W$ consecutive tickets backwards, starting with
terminal weight one. For a block with incoming weight $Y$ from
later blocks and $\beta=\prod q_i$ in this block, use the new weight
\begin{equation}\label{eq:weight}
 \begin{cases}
 Y\prod_i(q_i/d_i),&\text{all tickets pass},\\[2pt]
 \displaystyle
 \left(\prod_{i<j}q_i/d_i\right)\frac{1-q_j}{1-d_j}
                    \frac{1-\beta Y}{1-\beta},
       &\text{first stop at }j.
 \end{cases}
\end{equation}
All indices in these products are within the block.
Since $\beta\le2^{-129}$, $q_i>1/2$ and $1-d_i\ge2^{-128}$,
induction bounds every weight between zero and $2^{128}$.
Indeed $\beta Y\le1/2$, each pass multiplier is below one, the stop
ratio is at most $2^{127}$ and the last fraction is at most two.
For \emph{each fixed} future, the all-pass contribution to the mean
over the block is $\beta Y$. Summing the first-stop contributions
gives
\[
 \sum_j\Big(\prod_{i<j}q_i\Big)(1-q_j)
       \frac{1-\beta Y}{1-\beta}=1-\beta Y .
\]
The mean is therefore one. Admit with probability $\gamma$
times the final weight. Under independent tickets this gives the
specified marginal $\gamma$. On all passes the future law is
weighted by $Y$. At a first stop the last fraction averages to one
over the future. Each passing label is uniform given a pass because the multiplicities are equal and weights depend only on the stops. Hence the first stop and all labels leading to it,
including the all-pass possibility, have precisely the ordinary
path law upon admission. Symbol choices on passes are still fair.

\subsection{How much one ticket affects the word}\label{sec:ticket}
The next estimate allows trials to use short common seeds at late
levels. Work with independent uniform tickets. Fix $f,s$. Let $P$
be the density of a word conditional on the tickets from depth $j$
onwards, averaging earlier tickets, admission, replacement and word
coins. Let $\bar P$ also average ticket $j$.

\begin{lemma}\label{lem:ticket}
For $0\le j<H$, with expectation over the conditional tickets,
\[
            \E\int (P-\bar P)^2/\bar P=O((H+1)2^{-j}).
\]
Here an integrand $0/0$ is zero.
\end{lemma}
\begin{proof}
For fixed later tickets $\bar P$ includes $P$ with weight
$2^{-128}$, so $P/\bar P\le2^{128}$ on the support. The divergence
is therefore bounded by a constant. This proves the claim for
$j<W$ since $W$ is fixed.

\lead{Conditioning at a block boundary}
For $j\ge W$ put $m=W(\floor{j/W}-1)$. Keep the tickets from
$m+W$ onward fixed, comparing a fixed ticket at $j$ with its uniform
average. This also fixes intervening tickets $m+W,\ldots,j-1$.
An upper bound averaged over these intervening tickets suffices by
joint convexity of $\chi^2$, which follows by Cauchy--Schwarz
with the common mixture weights.

The complete block starting at $m$ is still averaged. At either
initial state, each fixed ticket string defines a probability law
for the ordinary word coins, even if fields at and below a given
depth are resampled uniformly. Multiplying by~\eqref{eq:weight}
and integrating the word first thus gives just the weight. Its
average over this block is one for \emph{every} fixed future.
This holds for the full suffix, each such truncation, and before
or after averaging ticket $j$.

Now move one complete block earlier. On a stop, no field in the
suffix is used, and the last fraction in~\eqref{eq:weight} averages
to one since the later weight has mean one. On all passes the
block passes on the weighted suffix of mass one. Integrating the
block therefore prepends precisely the ordinary recurrence
\eqref{eq:dens}, level by level. Iteration gives that recurrence
on the whole prefix $[0,m)$, also with a truncated suffix. The
overall admission probability is $\gamma$ for either ticket law.
Rejection and replacement give identical components of the two
mixtures. By joint convexity we need only bound the ordinary tree
for each initial state, and use $P,\bar P$ for these two ordinary
densities in the rest of the proof. Their ratio has the same bound
because each conditional ordinary law has mass one.

\lead{Estimates for the suffix}
Write $G$ for the ordinary density from $m$ with weighting
\eqref{eq:weight}, averaged over the complete block at $m$.
It integrates to one for every fixed future and either state.
For $m\le l<H$ let $G_l$ make all fields at depth $l$ and below
uniform while keeping the weights. Put $G_H=G$, retaining the leaf.
Define
\[
 \sigma_i=\frac{q_i^2}{2Q_i},\qquad
 \tau_i=\frac{M_iq_i^2}{2d_i},\qquad
 A_{m,l}=\sum_{t=m}^l\prod_{i=m}^{t-1}\tau_i,\qquad
 V_r=2^{-r-X_r}.
\]
Taking expectations also over the remaining tickets, we claim
\begin{equation}\label{eq:suffix}
 \E\int G_l^2=O(A_{m,l}),\qquad
 \E\int |G-G_l|=O(\1_{\{l<H\}}2^{-X_l+X_m}).
\end{equation}
To prove the first estimate, apply Jensen to the average over the
block starting at $m$, then average over all tickets. For a fixed
ticket string, along the hidden path before $l$ a passing label contributes
$M_i/2$ to the squared integral, since the symbol is fair on two
points. A pass has probability $d_i$ and contributes $q_i/d_i$ to
the weight. The remaining weight after any string of passes is
bounded by $2^{128}$ even within a block, by the two alternatives
in~\eqref{eq:weight}. Stops and the leaf cost bounded factors.
Thus each initial pass costs
$d_i(q_i/d_i)^2(M_i/2)=\tau_i$ after averaging its ticket.
A forced zero costs $M_i\le2^{18}$ and a leaf costs at most two.
Summing over the first stop capped at $l$ and using Jensen gives the
first bound. For the second, shorter paths agree. On paths reaching
$l$ bound the absolute difference by twice the remaining mass, using
just one weight. The prefix product is $\prod_{i=m}^{l-1}d_i(q_i/d_i)
=\prod_{i=m}^{l-1}q_i$. For $l=H$ there is no difference by convention.

\lead{Splitting at the first observed zero}
If the observed path has no zero before $m$, its mass under the
averaged law is $V_m$ by~\eqref{eq:dens}. The density ratio bound
gives contribution $O(V_m)$. If the first zero occurs at $r<m$,
then for any cutoff $m\le l\le H$ its expected contribution,
averaged over the tickets from $m+W$ onward, is
\begin{equation}\label{eq:cut}
 O\left(V_r\left[
     \left(\prod_{i=r}^{m-1}\sigma_i\right) A_{m,l}
        +\1_{\{l<H\}}\prod_{i=r}^{l-1}q_i\right]\right).
\end{equation}
To verify this, let $D=P-\bar P$ in the ordinary branch and $D'$
the analogous difference with $G_l$ in place of $G$. For an absolute
constant $C$ we have $|D|\le C\bar P$, whence
$D^2/\bar P\le (D')^2/\bar P+2C|D-D'|$ since $D^2-(D')^2=2D(D-D')-(D-D')^2$. On a
$\bar P$-null set the left side of the divergence bound is zero.

Along the first $r$ nonzero symbols the common factors $c_i$
cancel once against the denominator. Under the product reference
measure the union of the nonzero branches has mass $Q_i$ at each
step. This gives $\prod_{i<r}Q_i c_i=V_r$ for both estimates.
At the first zero the remaining denominator is at least
$a_r=M_r(1-q_r)$, uniformly positive. We can thus integrate the
squared truncated difference against the product reference measure
from here on, at constant cost.

For fixed tickets let $D'_{i,h}$ denote the truncated difference
at a subtree of depth $i$ and state $h$. At $m$ it has integral
zero by the block calculation. Going backwards, the common stop
term $a_i$ cancels in~\eqref{eq:dens}. The difference at symbol
zero is $c_i\sum_{k\ne0}D'_{i+1,1-h}(w_k)$, and at symbol $k\ne0$
it is $c_iD'_{i+1,h}(w_k)$. Thus all these differences have integral
zero by induction. Distinct children depend on disjoint reference
coordinates, so their cross integrals are products of zero means,
even though they use the same fixed tickets. We use independence
only under the reference measure.

Consequently the zero branch and the union of nonzero branches
each contribute at most $c_i^2(M_i-1)/M_i=\sigma_i/2$ times the
largest next squared integral. At $r$ only the zero branch is
needed. For $D-D'$ the triangle inequality gives a multiplier
at most $2c_i(M_i-1)/M_i=q_i$ per level. At $m$ the squared
difference costs at most twice the sum of the two squared
integrals, and the absolute difference costs at most the sum of
the two truncation errors. Apply~\eqref{eq:suffix}, using Jensen
also for the density averaged over ticket $j$. This proves
\eqref{eq:cut}.

\lead{Choosing the cutoff}
Take the largest integer $m\le l\le H$ with $HX(l/H)+r\le m$.
If there is none, use $D^2/\bar P\le C|D|$ and propagate the absolute
bound to $m$, where two probability densities differ in $L^1$
by at most two. This gives $O(V_r\prod_{i=r}^{m-1}q_i)
=O(2^{-r-X_m})=O(2^{-m})$, since the test already fails at $m$.
If $l<H$ exists, the second summand including $V_r$ is
$2^{-r-X_l}=O(2^{-m})$ by maximality, the prefix approximation
and $X'\le1$. For $l=H$ it vanishes. For $m\le t\le l$ the binary logarithm of the first
summand corresponding to $t$ in $A_{m,l}$, including $V_r$, is at most
\begin{align*}
 &-r-X_r-(m-r)-2(X_m-X_r)+B_m-B_r\\
 &\qquad{}+S_t-S_m-2(X_t-X_m)+\zeta(t-m)\\
 &=-m+Z_t+R_r-F_m+\zeta(t-m)
 \le -m-(\xi-\zeta)t+O(1).
\end{align*}
Indeed $\log\sigma_i=-1-2x_i+b_i$ and
$\log\tau_i=s_i-2x_i-\log d_i$. By~\eqref{eq:cert} and the cutoff,
$Z_t+R_r+\xi t\le HF(X(t/H)+r/H)+O(1)\le F_m+O(1)$.
Since $\xi-\zeta>0$, summing over $t$ costs $O(2^{-m})$
for each $r$, with no factor $H$. There are at most $m$ first-zero
positions and the no-zero contribution is $O(V_m)$. Thus the sum
is $O((m+1)2^{-m})=O((H+1)2^{-j})$ since $j-m<2W$.
\end{proof}

\subsection{Sharing the seeds across trials}\label{sec:group}
At level $j$, partition the $T$ trials into groups of size at most
$2^j$ using $\ceil{T/2^j}$ groups. Give each group an independent
uniform seed of $p=C'\ceil{\log(n+2)}$ bits. For each trial at each
level use a public affine binary map from this seed to 128 bits.
The following argument chooses all maps once and for all.

\begin{lemma}\label{lem:group}
For sufficiently large fixed $C'$ one can fix maps so that for
every $(f,s)$ the joint word law is within $10^{-4}$ in total
variation of the law of $T$ independent trials.
\end{lemma}
\begin{proof}
Choose independent uniform affine maps. Starting with shared seeds,
replace one group at a time by independent tickets, in increasing
order of depth. Thus all earlier tickets are already independent.
At a replacement, condition on the tickets outside this group at
this and later levels. The word, admission and replacement coins are fresh per
trial. The other trials consequently factor out, and the comparison
law inside the group is a product of averaged one-trial laws.

For trial $a$ let $D_a$ be the divergence in Lemma~\ref{lem:ticket}
averaged over its current ticket with the future fixed. Relative to
the comparison product, the likelihood ratio is an average over
seeds of products of one-trial likelihood ratios. Explicitly,
for the current group $G$, write $L_{a,v}$ for trial $a$'s
conditional density at ticket $v$ divided by its ticket average.
If $\phi_a$ is the corresponding affine map, the ratio is
\[
 2^{-p}\sum_{z\in\bit^p}\prod_{a\in G} L_{a,\phi_a(z)}(w_a).
\]
The comparison product is independent of the current maps. Square
the display and average over those maps. Distinct seeds give independent
uniform output vectors, since a uniform affine map is pairwise
independent, so their cross expectation is one. Equal seeds give
the product of second moments. The expected group divergence is
therefore
\[
                    2^{-p}\left(\prod_a(1+D_a)-1\right).
\]
Averaging also over future maps and seeds makes the future ticket
vectors of different trials independent, since even for fixed seeds
their maps are independent. Thus Lemma~\ref{lem:ticket} bounds this
expectation by $2^{-p}(1+O((H+1)2^{-j}))^{|G|}
\le 2^{-p}\exp(O(H+1))$. This factorization uses the random
future maps and need not hold once they have been fixed.
Uncondition by convexity of variation. By Jensen and the variation
bound from divergence, the expected sum over at most $HT$
replacements and all four $(f,s)$ is at most
$2HT\,2^{-p/2}\exp(O(H+1))$. This is below
$10^{-4}$ for large enough $C'$ by~\eqref{eq:trials}. The triangle
inequality and averaging fix one design. This argument concerns the
transformed words alone. We account for the additional messages next.
\end{proof}

\subsection{Publishing the masks one address bit at a time}\label{sec:publish}
First suppose that a separate sender holds each $y_d$. The referee needs
the masks of~\eqref{eq:visible}. We expand the products before
transmission so that each row depends on only one address bit,
and check privacy for the entire expansion. A holder of several
bits simply concatenates the corresponding rows on the same tape.
This preserves the joint law and the total length.

Each trial needs one leading mask for $A_0$, and for every level
$i<H$ one mask for $A_{i+1}$ per nonzero label, reused by all nodes
at that level. The leading mask should be known to Alice in raw form
on admission and in visible form on rejection. At level $i$ a passing
ticket calls for its label's mask in raw form and all other masks
in visible form. A stop calls for all masks in visible form.
Choices are made even off the path.

For one group and one label, let $r$ be a trial's raw indicator.
It is a Boolean function of 128 bits, each affine in the seed. Its binary
multilinear polynomial on the seed therefore has degree at most 128.
Using the common list of monomials $v_l$, including the constant,
write $r=\sum_l\phi_l v_l$ with public coefficients depending on
the trial and label. The list length $L$ is $O(\log^{128}(n+2))$.
In the following formulas $C_d$ is the map for row $d$ of the
corresponding step in~\eqref{eq:visible}.

\ruletitle{Local publication}
Choose independent uniform $n$-bit vectors $a_l$ and independent
uniform blocks $b_{ll'd}$ of width $w_{i+1}$ for every \emph{ordered} pair $(l,l^\prime)$ (including the diagonal) and every $d$. For each of its own
bits $y_d$ the holder sends, for all indices,
\[
 p_{ld}=(a_l)_d+v_l y_d,\qquad
 q_{ll'd}=b_{ll'd}+v_l y_d C_d a_{l'} .
\]
For the leading mask use separate arrays per trial with one term,
$\phi_1=1$, $v_1$ the admission bit and width $w_0$.
Use independent arrays for distinct groups, labels and leading masks.
\ruleend

Contract $p$ with $\phi_l$ and $q$ with $\phi_l\phi_{l'}$.
Writing $a,b$ for the same contractions of the random arrays, one
gets
\[
                   p=a+ry,\qquad q_d=b_d+r y_d C_d a.
\]
Interpret $(p,q)$ as visible and invert~\eqref{eq:visible} to obtain
the raw mask $(p+y,(q_d+p_d C_d(p+y))_d)$. If $r=0$, Alice knows
the visible $(a,b)$. If $r=1$, she knows the raw
$(a,(b_d+a_d C_d a)_d)$. In either case she has the required form
without knowing $y$. The referee has both forms and does not need the
seed. Contracted masks may be correlated, and some may be identically
zero. Equation~\eqref{eq:tele} holds pointwise for all of them.

For later use denote the full uncontracted publication by $P_y$.
At each fixed address and fixed controls (seeds, tickets, admission
and potential replacement decisions) this is a bijective function of the arrays.
Indeed at a specified value of $P_y$ recover
$(a_l)_d=p_{ld}+v_l y_d$ for all $l,d$, then
$b_{ll'd}=q_{ll'd}+v_l y_d C_d a_{l'}$ separately in every block.
The leading arrays invert by the same rule. Thus every publication
has the same probability for each setting of the controls. Given
one publication $P_{y'}$ at any fixed $y'$, the joint prior of all
controls is unchanged, including dependencies induced by reused
seeds. The arrays are then determined by the controls. This
argument does not condition on two publications together. We sample the replacement decision
independently of the secret and use it only for $s=1$.

\subsection{How Alice generates the words}
For now allow Alice to send a whole candidate word per trial.
The referee transforms the candidate deterministically. Add $A_0$
to its leading bit. At each node of level $i<H$ add
$\sum_{k\ne0} k A_{i+1,k}$ to its symbol, using the raw masks of
the leading step and the labels on the path to this node for the
earlier steps in~\eqref{eq:tele}, and label $k$'s visible mask for
the current answer. Leave the leaf bits unchanged. This is a fixed
permutation given $D,y,P_y$. The referee applies the hit test to the
transformed word.

On rejection Alice knows $A_0$ and forces the transformed leading
bit to one. On admission she chooses a fair candidate leading bit
$e'$. On replacement or rejection she uses a uniform candidate
tree. For an ordinary tree she proceeds down the hidden path,
knowing the raw masks on the path so far. At a stop she knows all
current answers, and forces the transformed symbol to zero. At a
pass with label $k$ she chooses $z'$ uniformly from $\{0,k\}$
and writes the candidate symbol
\[
                   z'+\sum_{h\ne0,k} h A_{i+1,h}.
\]
The transformed symbol is $z=z'+k A_{i+1,k}$, still uniform on
$\{0,k\}$ at fixed arrays and controls. Alice continues at $k$.

The bit Alice tracks is the ordinary state plus $f$ plus all the
answers taken on the hidden path so far. Initially this is
$(f+e)+f+A_0=e'$. At a pass she adds $\1_{\{z'=0\}}$, since
$\1_{\{z=0\}}=\1_{\{z'=0\}}+A_{i+1,k}$ in $\bit$. At a reached
leaf she knows all raw masks on the path, so adding $J$ from
\eqref{eq:tele} gives the actual state. She generates the prescribed
leaf and takes all unused fields uniform. This construction realizes
the conditional trial law for each setting of the arrays and controls.
In particular Alice never needs the missing answer on a pass. The
flip records its effect on the tracked bit, and the terminal
identity removes all accumulated answers. All candidate coordinates
are generated locally from $D,s$ and the common tape.

\begin{lemma}[Conditioning on publications]\label{lem:condition}
The full candidate words before compression have the following
properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At every true address $y$ the error is below $0.001$ even
conditioned on any particular publication $P_{y'}$ at any address
$y'$ computed with the same tape.
\item At every false address $y$ the two candidate laws conditioned
on a fixed $P_y$ have variation below $0.001$.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first claim, conditioning keeps the control law unchanged.
The referee's permutation at $y$ might depend on the controls after
conditioning at $y'$. The actual transformed word still has the
specified law at each setting, which suffices for the error bound.
For the second claim the permutation is fixed by the conditioning at
$y$. Thus variation is exactly the variation of the transformed
mixtures. Use the independent estimates of Section~\ref{sec:tree}
and Lemma~\ref{lem:group} once for error and twice for variation.
The bounds are respectively $10^{-5}+10^{-4}$ and
$10^{-5}+2\cdot10^{-4}$. We make no privacy assertion at $y$
conditional on a different publication.
\end{proof}

\subsection{Compressing the forest and using only fair bits}
Write $L_s(w)$ for the density of Alice's candidate forest of $T$
words relative to uniform, fixing $D$, the controls and the arrays.
She can compute this density without the address. The independent
fair choices on the path and the unconstrained fields give a bound
$B=2^{O((H+1)T)}$, since only one path per trial is constrained
and all alphabets are bounded.

Write $c$ for the entire control setting and $U$ for the arrays.
Let $U_y(c,p)$ be the unique arrays giving $P_y=p$ at setting $c$.
Display the dependence on the setting as $L_s(w;c,U)$, suppressing
$D$. Choose a public list $w_1,\ldots,w_J$ of independent uniform
forests with repetitions allowed. For $\eps=10^{-4}$ require the
list mean of every test below to be within $\eps$ of its uniform
mean.
\begin{itemize}
\item For each $D,s,c,U$ use $L_s(w;c,U)$ and, for every true $y$,
\[
 L_s(w;c,U)\,\1_{\{\mathrm{Dec}(D,y,P_y(c,U),w)\ne s\}},
\]
where $\mathrm{Dec}$ transforms the forest and applies the hit test.
\item For each $D$, each false address $y$ and each value $p$ of $P_y$, use
\[
 \frac12\left|\E_c\left[
 L_0(w;c,U_y(c,p))-L_1(w;c,U_y(c,p))\right]\right|.
\]
\end{itemize}
In the last display $c$ has its prior law by the publication
bijection. The expectation must precede the absolute value.
Its uniform mean after taking the absolute value and dividing by
two is the conditional variation in Lemma~\ref{lem:condition}(ii).

All tests lie in $[0,B]$. Their number is at most
$2^{2^n+n^{O(1)}}$. Indeed $D$ uses $2^n$ bits, and the seeds,
gate outcomes, arrays and publications have polynomial descriptions
by~\eqref{eq:trials} and Section~\ref{sec:publish}. The full
forest is the argument common to the tests. Applying
Hoeffding's inequality~\cite[Theorem~1, (2.3)]{Hoeffding} to each
test divided by $B$ and taking a union bound, we can fix such a
list with $J=O(\eps^{-2} B^2(2^n+n^{O(1)}))$. Its index needs
\begin{equation}\label{eq:idx}
                 a=\ceil{\log J}=O((H+1)T+n)
\end{equation}
bits. The list itself is public and may be arbitrarily large.

\lead{Normalization on indices}
At each setting put
\[
 Z_s=J^{-1}\sum_{i=1}^J L_s(w_i;c,U),\qquad
 \Pr_s[i\mid c,U]=\frac{L_s(w_i;c,U)}{JZ_s}.
\]
Alice samples this index and the referee uses $w_i$. Equal forests
at distinct indices are separate outcomes. We have $|Z_s-1|\le\eps$,
so $Z_s>0$, and
\[
 \sum_i\left|\Pr_s[i\mid c,U]-J^{-1}L_s(w_i;c,U)\right|
       =|1-Z_s|\le\eps .
\]
For a true address, the weighted error test costs $\eps$ and
normalization costs at most $\eps$ at every setting. This remains
true on averaging over the settings compatible with $P_{y'}$.
For a false address and its actual publication, the second test
gives the half-$\ell_1$ distance of the unnormalized mixtures
on indices up to $\eps$. Normalizing changes that distance by
at most $(\eps+\eps)/2$, by convexity and the last display.
Thus the respective upper bounds increase by at most $2\eps$.
No approximation to the whole uniform law by a small support is
required.

\lead{Fair coins}
For a distribution on $m$ outcomes use
$h=\ceil{\log(m/\eps)}$ fair bits. Round $2^h$ times each mass
down, and add one unit at distinct positive remainders until the
sum is $2^h$. The resulting variation is at most $m2^{-h}\le\eps$.
First round the joint admission and potential replacement decisions
for all trials given their tickets, independently of $D,s$ and the
arrays. This takes $O(T)$ bits. Then round the index law at each
setting, using $O(a+1)$ bits. Seeds and mask arrays stay uniform.

At any fixed publication the controls have their respective priors
before and after rounding, and array inversion is the same deterministic
map. Thus, even conditional on $P_{y'}$, the change in the joint law
of controls, arrays and index is at most $\eps+\eps$ by first changing
the control law and then the conditional index law. This costs
$2\eps$ for error and $4\eps$ across the two laws for privacy.
Both estimates in Lemma~\ref{lem:condition} after compression and
rounding are therefore below $.01$. Alice's only message at this
stage is the index.

\subsection{From small error to perfect disclosure}\label{sec:correct}
We use the amplification of Applebaum et al.~\cite[Section~5,
proof of Theorem~12]{AARV} with the parameters of Bogner and
Verduyn Lunel~\cite[Section~4.1, Eq.~(10)]{BV}. In particular,
for $b=200(n+1)$ their code existence argument gives nested binary
linear codes $C_0\subset C$ of dimensions $b/2,b/2+1$ respectively,
with both $d(C_0^\perp)$ and $d(C)$ greater than $b/10$.
We need the error bound even after fixing the publications at a
possibly different address.

\lead{Amplification}
For fixed $v\in C\sm C_0$ encode $s$ by a uniform codeword in
$C_0+sv$. Use independent tapes for the $b$ coordinate protocols.
This uses $b/2$ fair bits for the codeword.
Denote the whole vector of address publications again by $P_y$.
For each fixed codeword the publication likelihood is the same product of uniform
laws. Conditioning on $P_{y'}$ thus preserves the uniform coset
law and, given the codeword, conditions each coordinate tape only
on its own publication.
Conditional on any $P_{y'}$ and fixed codeword, true-address errors
at $y$ are independent with probabilities at most $.01$.
Nearest-codeword decoding, with a fixed tie rule, recovers the
codeword whenever there are fewer than $b/20$ errors. The probability
of failure in reading the coset is at most
\[
         5^{-b/20}1.04^b<\eta,\qquad \eta=2^{-b/20},
\]
by applying Markov's inequality to five raised to the number of
errors, since $2(1.04)^{20}<5$. The bound is uniform in the codeword.

At each fixed false-address publication the two index laws for
each coordinate have common mass at least $.99$. Scale their
pointwise minimum to mass exactly $.99$. Use this common part
with probability $.99$ and otherwise the respective residual law,
normalizing each part to a probability law. The indicators for the
residual positions can be taken independent of the codeword and of
one another. For any pattern of at most $b/10$ residual positions,
the codeword projection there is uniform
under either coset. Indeed failure of surjectivity from $C_0$ would
give a nonzero vector of $C_0^\perp$ supported there. Thus the two
index-vector laws agree conditional on any such pattern of residual
positions. The probability of more residual positions is at most
$10^{-b/10}1.09^b<\eta$ by exponential Markov, since
$2(1.09)^{20}<100$. This bounds variation. The common-part
decomposition is only an analysis of the laws.

\lead{Overriding every decoding failure}
The test for bad tapes in~\cite[Section~4.2]{BV} ranges over both
inputs. Here a union bound over all $2^{2^n}$ databases would
lose too much. In the spirit of~\cite{Bogner}, we fix Alice's
database and use the
two-address guarantee of Lemma~\ref{lem:condition} after compression.
Using her tape, Alice tests the amplified decoder at all true
addresses, forming the hypothetical publications there herself.
Internally append a flag and the secret bit if any test fails, and
two zeros otherwise. Let $A$ denote the resulting $d=ba+2$ bits.
With the flag taking precedence, this string always decodes. At
any fixed publication the probability of changing the two zero
bits is at most $N\eta$ by a union bound over the at most $N$
true addresses at this same $D$. This uses accuracy at each tested
address conditioned on the chosen publication, without assuming
independence among those tests. Thus for a
fixed false address and publication the two conditional laws $\rho_s$
of $A$ satisfy
\begin{equation}\label{eq:balance}
       \delta=\TV(\rho_0,\rho_1)\le(1+2N)\eta<1/(N-1).
\end{equation}

\lead{Balancing the remaining discrepancy}
Grinko's exact privacy repair~\cite[Lemma~7]{Grinko} uses a hidden
guess of the other input for quantum messages. We apply the classical
balancing identity of Bogner and Verduyn Lunel~\cite[Section~4.3,
Eqs.~(13)--(14)]{BV} to the \emph{conditional} laws in~\eqref{eq:balance}.
For a false address and a specified publication, take $\sigma_0$
and $\sigma_1$ to be $N-1$ times the positive and negative parts of
$\rho_1-\rho_0$, respectively, augmented at the same fixed atom by
$1-(N-1)\delta$. Each part has mass $(N-1)\delta$, so these are probability
laws. At a true address take $\sigma_s=\rho_s$, now denoting
the corresponding conditional law of $A$ at that true address. Guess an address uniformly using fresh common bits.
Alice computes its publication and uses fresh bits to sample $V$
from its $\sigma_s$. The laws can be tabulated by exhaustive
enumeration. More precisely, fix $D,s$, the guessed address and
its publication. Let $R$ count all nonarray fair bits before
correction, including codeword coins, seeds, rounded decisions
and index-sampling bits. For each assignment the controls are
determined without the arrays and there is exactly one compatible
array assignment. Thus all $2^R$ compatible strings have the same
conditional probability. The laws $\rho_s$ have masses in
$2^{-R}\mathbb Z$, as do their differences, positive parts, integer
multiples and the common leftover mass. A table on $R$ fresh bits
samples $\sigma_s$ exactly. In particular no unsupported output
can occur.

For holder $i$ let $x_i$ indicate equality of its address block
with the guess. Deliver only
\[
                         W=A+(A+V)\prod_{i=1}^k x_i .
\]
At a fixed actual publication, a match has probability $1/N$
independently of $A$. On a match the guessed publication equals
the real one, and the sample law depends only on this publication,
the address, $D$ and $s$. For a false address the resulting
$((N-1)\rho_s+\sigma_s)/N$ is identical for both secrets by
$\sigma_0-\sigma_1=(N-1)(\rho_1-\rho_0)$. For a true address $A$ always decodes by the override.
On a match $V$ belongs to the support of the same conditional law,
so it too decodes to $s$ on every tape.

\lead{Private delivery by simultaneous messages}
In the distributed correction the selection bit is a product of
local comparisons. We simulate all additional messages from the
selected string, even given the earlier publications.
For related private product constructions see~\cite[Theorem~5.1]{LVW18}
and~\cite[Definition~10.12 and Lemma~10.13]{Rag26}. We use one
recursion for the whole vector.
For general vector inputs $P,D'$ of Alice the desired output is
$P+xD'$ with $x=\prod_i x_i$. With no remaining holder send
$P+D'$. Otherwise use fresh uniform common $r\in\bit$ and $d$-bit
vectors $S,T'$. Alice sends
\[
                    B=D'+S,\qquad E=P+rB+T'.
\]
The first holder becomes the vector sender for the recursion with
inputs $(r,T')$ and $x_1(1,S)$. The remaining holders use their
same local bits. This delivers $(h,G)=(r,T')+x(1,S)$ to the referee.
Output $E+hB+G=P+xD'$. At every fixed input the triple $(h,B,G)$
is uniform since $r=h+x$, $S=B+D'$ and $T'=G+xS$ recover
the three fresh masks. Given the output $W$, sample $(h,B,G)$
uniformly, set $E=W+hB+G$ and simulate the entire recursive
transcript given $(h,G)$, ending with the output itself at the
base case. The recursive masks are fresh, so this simulation is
valid even conditional on the sampled triple. This proves privacy by induction, also
jointly with any prior publication on which the inputs depend.
All messages are simultaneous since each new sender knows its
inputs from its own bit and the common tape.

\Needspace{7\baselineskip}
Apply the recursion with $P=A,D'=A+V$. Neither $A$ nor the guess
is separately disclosed. The address publications are uniform
independently of $s$, and the conditional output and simulation
arguments give equality of the full transcript laws on every false
input. The delivery algorithm uses only fresh shared masks and local
comparisons at the address holders, so all their messages are
functions of their local inputs and the tape alone.

\lead{Small address lengths}
Any finite initial range of $n$ can also be handled directly. Use an independent fair pad $r_{z,i}$ for every
address $z$ and holder $i$. Alice sends $D_z s+\sum_i r_{z,i}$
for each $z$, and each holder sends its pad on matching blocks
and zero otherwise, in fixed slots. At $z=y$ all pads are available.
For every other $z$ an independent missing pad hides that entry,
jointly across $z$. Thus this fallback satisfies the same functional
restriction on the holders.

\Needspace{15\baselineskip}
\subsection{Total bit count and conclusion}\label{sec:count}
Write $\Lambda=\log(n+2)$. The table separates the cost of one
forest from the cost of delivering the corrected secret. It counts
all address senders together. The same upper bounds cover the shared
bits used for the corresponding random arrays or choices.

\begin{center}\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
Operation & Bit bound\\\midrule
Leading masks per copy & $O(nT\Lambda^4)$\\
Grouped masks per copy & $O(nT\Lambda^{261})$\\
Seed and gate coins per copy & $O((H+1)T\Lambda)$\\
Index before private delivery & $a=O((H+1)T+n)$ per copy\\
Amplification and override & $b=200(n+1)$ copies and two bits\\
Private delivery & $(2k+1)d+k^2$ transmitted, $d=ba+2$\\
\bottomrule
\end{tabular*}
\end{center}
Each recursive step sends two vectors and uses one bit more than
their combined length in fresh randomness. The dimension grows by
one, ending with one vector of length $d+k$. The total is
\[
 2\sum_{i=0}^{k-1}(d+i)+d+k=(2k+1)d+k^2
 \quad\text{bits sent},\qquad
 \sum_{i=0}^{k-1}(1+2(d+i))=2kd+k^2
 \quad\text{fresh bits}.
\]

For one group and one label the full publication costs
$L+w_{j+1}L^2$ bits per address bit with the same number of array
bits. The leading masks cost $O(T\ell^4)$ per address bit in a
single copy. The alphabet sizes are bounded, and
\[
 \sum_{j<H}2^{j+1}\ceil{T/2^j}\le2HT+2(2^H-1)=O((H+1)T)
\]
since $2^H=O(T)$ by~\eqref{eq:trials}. Using
$w_{j+1}=O(2^{j+1}\ell^4)$ and $L=O(\log^{128}(n+2))$ this costs
$O(n T\log^{261}(n+2))$ bits in one copy. The seed bits, gate bits
and list sampling fit this bound as well. There are $b=O(n)$ copies,
$k\le n$ and $d=O(n((H+1)T+n))$ by~\eqref{eq:idx}. The code sampling,
the $n$-bit guess and the $R$-bit conditional sampler use only
shared randomness. Here $R$ is bounded by one amplified tape
length. The amplification transmits $b$ copies of the address
publications and the selection transmits $(2k+1)d+k^2$ bits,
including Alice's messages. The $b$ indices and the override are
internal inputs to selection. The $2kd+k^2$ selector coins are
additional to the tapes already counted. Hence both total communication and
shared fair bits are
\[
 O(n^2 T\log^{261}(n+2))
       =O(n^{3+\Delta}\log^{262}(n+2)).
\]
Indeed $H=\log n+O(1)$, so~\eqref{eq:trials} gives
$T=O(n^{1+\Delta}\Lambda)$. The two monomial indices contribute
$2\cdot128$ powers of $\Lambda$, row width contributes four,
summation over depths contributes one and the trial count contributes
one. This accounts for all $262$ powers before the reduction to
secret sharing.

For a partition into $k$ blocks, the private selection uses one
comparison per block. The bound is uniform over partitions. Alice
sends $O(d+k)$ bits. A holder of $n_i$ bits pays for the publication
of just those rows and $O(d+k)$ selector bits, hence
$O(n_i n^{2+\Delta}\log^{262}(n+2))$ bits. In particular a holder
of one bit need never evaluate a linear transformation of the whole
address. This completes the proof of Theorem~\ref{thm:lookup}.
\hfill$\square$
\end{document}